\documentclass[11pt,a4paper,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{[<570EB7B6A2C39B450D9844CF8C76C3AD><570EB7B6A2C39B450D9844CF8C76C3AD>]}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,xurl,booktabs}
\usepackage[textwidth=158mm,textheight=233mm,headheight=14pt,headsep=16pt]{geometry}
\definecolor{ink}{HTML}{144866}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Ke Yu},pdftitle={Energy minimization for signed complete real mutually unbiased bases}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}

\newcommand{\op}{\mathrm{op}}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\fn}[1]{\lVert#1\rVert_{\mathrm F}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{\mbox{Hexagon:#1}}}

\DeclareMathOperator{\tr}{tr}

\allowdisplaybreaks[2]
\newcommand{\dd}{\,\mathrm d}

\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cJ}{\mathcal J}

\newcommand{\divi}{\mathsf D}

\newcommand{\av}[1]{\overline{#1}}
\newcommand{\off}{\mathrm{off}}
\newcommand{\Pow}{\mathcal G}
\newcommand{\half}{\tfrac12}
\newcommand{\Sphere}{\mathbb S}
\newcommand{\ttt}[1]{\texttt{#1}}
\newcommand{\ThetaD}{(d\log d)^{1/3}}
\title[Energy of signed mutually unbiased bases]{Energy minimization for signed complete real mutually unbiased bases}
\author{Ke Yu}
\thanks{Preprint, version 1.0-rc1. ORCID \href{https://orcid.org/0009-0005-8320-6534}{0009-0005-8320-6534}.}
\date{}
\begin{document}
\begin{abstract}
In all sufficiently large dimensions $d$ we compare the energy of
$d(d+2)$ arbitrary points on the unit sphere with that of the signed
union of a complete set of real mutually unbiased bases.
For inner product $t$, the comparison holds for every integer power
$(1+t)^p$ with $p\ge C\ThetaD$, where $C$ is absolute. It also holds
for absolutely monotone potentials with logarithmic derivative at zero
at least $C\ThetaD$, including exponential and inverse-power
potentials in this range. Equality characterizes the full class of
signed complete systems. A stability bound gives exact reconstruction
from a small energy excess and a packing gap in dimensions without a
complete system. We use a matching derived from the energy, tensor
inequalities on the four contacts between two pairs, and a
computer-assisted scalar comparison. A single quadrature shows why
two-point linear programming alone cannot give these energy bounds.
The results give a partial answer to the question of universal optimality
for Kerdock spherical codes.
\end{abstract}

\maketitle
\section{Introduction}

A real orthonormal basis gives $2d$ points on the unit sphere in
$\R^d$ by taking both signs of each vector. Two bases are
\emph{mutually unbiased} if all cross inner products have absolute value
$d^{-1/2}$. A family of $d/2+1$ pairwise mutually unbiased bases is
called complete. This size is a universal upper bound by orthogonality of
the $(d-1)$-dimensional spaces of traceless matrices diagonal in the
respective bases. We call the union of the signed bases a
\emph{signed complete system}.

Write
\[
             n=d(d+2),\qquad a=d^{-1/2}.
\]
For $X=(x_1,\dots,x_n)$ in $\Sphere^{d-1}$ put $t_{ij}=x_i\cdot x_j$.
We sum over \emph{ordered} pairs of distinct labels, denoted by
$\off$. Our comparison is
\begin{equation}\label{eq:benchmark}
 \cE_f(X)=\sum_{\off} f(t_{ij})\ \ge\
 n\left[f(-1)+(2d-2)f(0)+\frac{d^2}2\big(f(a)+f(-a)\big)\right]
 =:\cE_f^* .
\end{equation}
The right side follows by counting in a signed complete system.
We use it as a real number even when no such system exists.
Repeated points are allowed. All potentials have their limiting value
at 1, which may be infinite.

\begin{theorem}\label{th:main}
There are absolute $C,d_0>0$ with the following property. Let $d\ge d_0$
and let $f$ be absolutely monotone on $[-1,1)$ with $f(0)>0$. If
\begin{equation}\label{eq:slope}
                 f'(0)/f(0)\ge C\ThetaD ,
\end{equation}
then \eqref{eq:benchmark} holds. Equality holds precisely for signed
complete systems. In particular the conclusion holds for
\[
 (1+t)^p,\qquad \exp(\alpha t),\qquad (1-t)^{-\alpha}
\]
when the respective parameter is at least $C\ThetaD$, with $p$ integral
and $\alpha$ real.
\end{theorem}

Here absolutely monotone means smooth in the interior with all
derivatives, including order zero, nonnegative, and continuous at $-1$.
The condition is sufficient. In Theorem~\ref{th:mixtures} we give a
more general test that permits arbitrary positive combinations of
shifted powers through degree five at no cost.
In the convention of chordal potentials, $e^{-\beta\|x-y\|^2}$ has
$\alpha=2\beta$ up to multiplication of the function by a positive
constant, and $\|x-y\|^{-s}$ has $\alpha=s/2$.

\subsection{The question for Kerdock codes}
The classical constructions in dimensions $d=4^k$ give complete real
systems and hence Kerdock spherical codes after taking signs
\cite{CKM,CDL}. Cohn, de Laat and Leijenhorst
\cite[Section 1.4, p.~9]{CDL} proved universal optimality for the
288-point code in dimension 16 and asked whether the higher-dimensional
Kerdock spherical codes are universally optimal. In dimension four no
24-point configuration is universally optimal
\cite[Corollary 1.5]{ChengYu}. Theorem~\ref{th:main} addresses the
energy question in a range of potentials uniform over all sufficiently
large dimensions. It leaves open the full comparison for absolutely
monotone functions, and the proof gives no numerical threshold for
the dimension. No congruence classification of complete systems is
assumed or implied. For the different question of finiteness of
universal optima at a fixed dimension, see Ning~\cite{Ning}.

There are two distinctions of scope.
First, the projective configurations of $n/2$ lines are already
universally optimal by the sharp-code theory of Cohn and Kumar
\cite[Theorem 8.2]{CK}, as recorded in \cite[Section 2.4, Table 2.1]{CKM}.
Between two signed pairs the energy reduces to a constant multiple of
$f(\sqrt u)+f(-\sqrt u)$ at squared line product $u$. Its power series
in $u$ has nonnegative coefficients. Consequently the projective result
handles antipodal competitors. Here the near-antipodal pairs of a
competitor must themselves be deduced from its energy.
Second, the packing question for $d=4^k$, $k\ge2$, is settled by
\cite{CDL,Cheng}. The companion paper \cite{YuPacking} treats
the spherical assertion of \cite[Conjecture~1.4]{CDL} on
three-point packing bounds. The proof packages share estimates
for actual configurations. Neither main theorem uses the other.
We build on Cheng's use of nearly opposite pairs and a tilted quartic
under an upper bound on the inner products
\cite[Lemmas~3.2, 3.4 and~4.1, \S5]{Cheng}. Cheng also obtains
stability under a cap hypothesis \cite[Theorem~1.1(b) and
Corollary~7.1]{Cheng}. Here we deduce the matching directly from
the energy, allowing violations of the target cap and charging
them to the potential.

\subsection{Stability and a gap}
Use Frobenius norms on tensors, denoted by $\fn{\cdot}$, and let $z$
be uniform on the unit sphere. Define
\[
 T_j(X)=\sum_i x_i^{\otimes j},\quad
 D_j=\fn{T_j(X)-n\E z^{\otimes j}}^2,\qquad
 w(t)=(t^2-a^2)^2 .
\]
For a matching of the labels let $m$ count uncovered labels and let
$H$ be the sum of $\|x_i+x_j\|^2$ over its edges, counted once. Put
\begin{equation}\label{eq:geom}
 M=D_4+\min_{\rm matchings}(H+m),\qquad
 \Psi(t)=(1+t)w(t)\min(1,t^2/a^2).
\end{equation}
The minimum includes the empty matching.

Every potential under consideration has an expansion
$f(t)=\sum_{j\ge0}b_j(1+t)^j$ with $b_j\ge0$. Indeed all right
derivatives at $-1$ exist by monotonicity and the fundamental theorem
of calculus. At $0<x<y<2$ the integral remainder after order $k-1$
for $f(x-1)$ is at most $(x/y)^k f(y-1)$, by rescaling the integral
to the unit interval. The converse follows by differentiation.
For $j\ge6$ define
\begin{equation}\label{eq:weight}
 \divi_j=\sum_{r\ge0}(r+1)d^{-r}\binom{j-1}{4+2r},
 \qquad W_f=\sum_{j\ge6} b_j\divi_j .
\end{equation}
We set a binomial coefficient to zero above its range. These weights
measure the remainder of a cubic Hermite interpolation.

\begin{theorem}\label{th:quant}
Under the hypotheses of Theorem~\ref{th:main}, put
$\omega=\min\{1,f'(0)^2/(d f(0)^2)\}$. Then $0<W_f<\infty$ and
\[
  \Delta_f:=\frac{\cE_f(X)-\cE_f^*}{W_f}
        \ \ge\ c\min\Big\{d,M+\omega\sum_{\off}\Psi(t_{ij})\Big\}.
\]
If $\Delta_f\le c'\omega/d^2$, there is a signed complete system
$(y_i)_{i=1}^n$ with
$\sum_i\|x_i-y_i\|^2\le C'\Delta_f/\omega$.
The constants $c,c',C'$ are positive and absolute.
\end{theorem}

\begin{corollary}\label{cor:gap}
In every sufficiently large dimension admitting no complete family,
every $n$-point configuration satisfies
\[
                   \max_{\off} t_{ij}\ \ge\ d^{-1/2}+c d^{-9/2} .
\]
For odd $d$ the last summand can be replaced by $c d^{-5/2}$.
\end{corollary}

The reconstruction step is constructive up to the choice of labels
and an orthogonal alignment. It converts an aggregate moment and
contact error into exact block sizes and exact sign-matrix identities.
For comparison, stability theorems for fixed Delsarte-tight codes
\cite{BG} use a different starting hypothesis.
In fact a single positive two-point distribution of mass $n-1$ per
row gives strictly less energy than \eqref{eq:benchmark} for every
potential in Theorem~\ref{th:main}, even with all harmonic degrees
retained (Proposition~\ref{prop:lp}).

\subsection{Strategy}
The main issue is the comparison for a single integer power. We use
two polynomial lower bounds on the energy, one of which retains a
signed residual on individual contacts. The first comparison forces
a matching covering most labels. A fourth-moment argument improves
the total squared error of that matching and the number of uncovered
labels to order $d$. To see the remaining obstruction, replace two
matched pairs by their midpoints and half differences. The four
contacts between them have the form
\[
                   b+\sigma c+\tau e+\sigma\tau r,\qquad
                      \sigma,\tau\in\{-1,1\}.
\]
The residual can have either sign even when the midpoints are very
small. We complete a square in the fourth harmonic and then a second
square in a Gram matrix to control the sum of these four values.
Mixed terms of odd degree with nonnegative total sum are essential
in the scalar comparison.

There are two natural scales, $1/p$ and $a$. We treat $pa\to0$
separately, since there even the errors from omitting the diagonal
of a positive kernel must be small relative to the matching defect.
For $pa$ bounded away from zero we use an exact ordering of the
residuals in the integer degree. It reduces the unbounded range of
degrees to estimates at finitely many positive parameters. The
only computer-assisted steps are scalar inequalities independent of
dimension. Appendices~\ref{app:small}--\ref{app:replay} give the
reductions and the verification procedures.

\section{Two comparison identities}\label{sec:comparison}

All implicit constants below are absolute unless a dependence is
indicated or a limiting parameter has been fixed. A bound of the form
$o(Y)$ with $Y\ge0$ means a bound in absolute value by $\eps Y$ with
$\eps\to0$, allowing $Y=0$.

\subsection{The reduction to powers}
Let $f_p(t)=(1+t)^p$ and write
\[
 e_p=(\cE_{f_p}(X)-\cE^*_{f_p})/\divi_p,\qquad
 B_X=\min\{d,M\}.
\]
The main technical assertion is the following.

\begin{theorem}\label{th:single}
For absolute positive $c,C,d_0$, all $d\ge d_0$ and integers
$p\ge C\ThetaD$ one has $e_p\ge c B_X$.
\end{theorem}

We argue by contradiction. It suffices to exclude a sequence with
\begin{equation}\label{eq:seq}
 d\to\infty,\qquad p^3/(d\log d)\to\infty,\qquad e_p\le o(1)B_X
\end{equation}
and $B_X>0$. We justify the omission of $B_X=0$ below. In the
negation of the theorem take the proposed values of $d_0,C$ tending
to infinity and $c$ tending to zero. Pass to a subsequence with
$pa\to z\in[0,\infty]$ and set
\[
                  k=\min(p,\sqrt d),\qquad k^2\le d,\quad
                  d\log k=o(k^3).
\]
We will make two uses of the allowance in \eqref{eq:seq}, as an
additive $o(d)$ and as a relative error on a possibly much smaller
scale.

\subsection{Moment identities}
The uniform second moment is $I/d$. The fourth moment multiplied by
$n$ is the sum of the three placements of two identity matrices.
These follow by rotation invariance and taking traces. Including
one diagonal entry per row, the benchmark moments through degree
five are $n,0,n/d,0,3,0$ per row. In particular the differences of
complete sums of $t^j$ from the benchmark are $D_j$ for
$1\le j\le5$, by expanding the squared norm. We use the positive definite monic
zonal polynomials
\begin{equation}\label{eq:zonal}
 t,\qquad t^2-a^2,\qquad t^3-\frac{3t}{d+2},\qquad
 t^4-\frac6{d+4}(t^2-a^2)-\frac3{d(d+2)} .
\end{equation}
Indeed they give the inner products of the traceless parts of the
corresponding tensor powers. This can be verified by removing the
traces, as in \eqref{eq:proj} below for degree four. Denote their
complete sums on $X$ by $\cH_j$. They vanish on the benchmark.
In particular
\begin{equation}\label{eq:trfree}
       \cH_2=D_2,\qquad \cH_4=D_4-\frac6{d+4}D_2\ge0 .
\end{equation}
For a polynomial $P$ of degree at most four we write
$\cL(P)=\sum_{j=1}^4\widehat P_j\cH_j$ for the contribution of the
coefficients in \eqref{eq:zonal}. Diagonals cancel in all
comparisons.

If $M=0$, all pairs are opposite and the moments through degree
four are exact. Odd powers cancel on the full matrix. On deleting
the diagonal and the mate of each point, compare even powers
$t^{2l}$, $l\ge3$, by multiplying the tangent inequality for $u^{l-1}$
at $a^2$ by $u=t^2$. The lower bound uses only the second and fourth
moments, and is exact at $u=0,a^2$. Thus all powers $f_p$ have
nonnegative excess. At $p\ge6$ equality requires every remaining
entry to have $t^2\in\{0,a^2\}$ by the strict inequality at $l=3$.
The reconstruction in Theorem~\ref{th:round} with zero error
identifies the signed complete systems. This proves the reduction.

\subsection{A random integer from interpolation}
Fix an integer $p\ge6$. Let $I(t)=\sum_{i=0}^3 I_i t^i$ interpolate
$f_p$ with values and first derivatives at $-a,a$. Define
\[
   r(t)=\frac{f_p(t)-I(t)}{w(t)},\quad
   Z(t)=\frac{r(t)-r(-1)}{\divi_p},\quad L=Z'(0).
\]
Use the polynomial extension at the double nodes.

\begin{lemma}\label{lem:law}
Write $A_j=[v^j]((1-v)^2-a^2v^2)^{-2}$. Then
\begin{align}
 r(-1)&=A_{p-4},\qquad I_3=A_{p-3},\qquad
 \divi_p=r(0)-r(-1)=\sum_{j=0}^{p-5} A_j, \notag\\
 Z(t)&=\E(1+t)^K,\qquad
 \Pr(K=i)=A_{p-4-i}/\divi_p\quad(1\le i\le p-4).\label{eq:law}
\end{align}
In particular $Z(-1)=0,\ Z(0)=1$, and
\begin{equation}\label{eq:L}
       \frac{p}{5+ap}\ \le\ L\ \le\
              \min\{p/5,(1+a)/a\}.
\end{equation}
\end{lemma}

\begin{proof}
The divided difference of $x^p$ at $l+1$ nodes is the complete
homogeneous polynomial of degree $p-l$ in the nodes. This follows
by applying the recursion to $\sum_{p\ge0}v^p x^p=1/(1-vx)$.
Take the four nodes $1-a,1-a,1+a,1+a$ for $I_3$, and adjoin $1+t$
for $r(t)$. This gives \eqref{eq:law}, since
\begin{align*}
 \sum_{p\ge5}\big(r(0)-r(-1)\big)v^p&=
  \frac{v^5}{(1-v)((1-v)^2-a^2v^2)^2},\\
 \sum_{p\ge5}r'(0)v^p&=
  \frac{v^5}{(1-v)^2((1-v)^2-a^2v^2)^2}.
\end{align*}
The symbols inside the sums use the interpolant at each degree.
Expanding the first expression gives \eqref{eq:weight}.
Writing $w_j=(j+1)a^{2j}\binom{p-1}{4+2j}$, the second gives
$\divi_p L=\sum_j w_j p/(5+2j)$. On the support with $j\ge1$,
\[
         4j^2 w_j \le a^2(p-2j-3)(p-2j-4) w_{j-1}.
\]
Thus for $J$ with probabilities proportional to $w_j$ we have
$2\E J\le ap$, and Jensen gives the first bound in \eqref{eq:L}.
The upper bound $p/5$ is immediate. Finally
\begin{equation}\label{eq:Aratio}
          1+a\le A_j/A_{j-1}\le(1+a)(j+3)/j\qquad(j\ge1).
\end{equation}
Multiply by one designated large node for the lower bound. For the
upper bound extend each monomial by one of the four nodes with weight
one more than its present exponent. Each resulting monomial has
total weight $j$, whereas the sum of the extension weights was
$j+3$. Hence the masses of $K$ decrease at least geometrically with
ratio $1/(1+a)$. Its tail at $i$ is at most $(1+a)^{1-i}$, giving
the remaining upper bound.
\end{proof}

We need two further consequences. The geometric domination gives
\begin{equation}\label{eq:geomz}
 Z(t)\ge\frac{a(1+t)}{a-t}\quad(-1\le t\le0),\qquad
 Z(t)\ge(1+t)^L\quad(-1\le t\le1),
\end{equation}
the second by Jensen. When $k\to\infty$, the first atom is comparable
to $1/k$, and so are the first $\lfloor k/4\rfloor$ atoms. Indeed
the first is at least $\max(1/(p-4),a/(1+a))$, and the upper ratio
in \eqref{eq:Aratio} makes those atoms comparable to the first one.
A finite geometric sum now gives
\begin{equation}\label{eq:zlower}
     Z(t)\gtrsim (1+k|t|)^{-1}\qquad(-1/2\le t\le0).
\end{equation}

\subsection{The signed residual}
Define
\begin{gather*}
 Q=I+r(-1)w,\quad \rho=a^2 L/3,\qquad
 P_0=Q/\divi_p+w,\qquad P=P_0-\rho(t^3-3a^2t),\\
 R_0=w(1-Z),\qquad R=R_0-\rho(t^3-3a^2t),\qquad
 \cL_0=\cL(P_0),\qquad\cL=\cL(P).
\end{gather*}
The exact relations $f_p=Q+\divi_p wZ$ and
$f_p/\divi_p=P_0-R_0=P-R$ yield
\begin{align}
 U+\cL(Q/\divi_p)&=(2d-2)n a^4+e_p,\qquad
       U=\sum_{\off} w(t_{ij})Z(t_{ij}),\label{eq:pre}\\
 e_p&=\cL+nR(-1)-\sum_{\off}R(t_{ij}).\label{eq:tilted}
\end{align}
Equation \eqref{eq:tilted} also holds with subscripts 0.
Indeed $R(0)=0$ and $R(a)+R(-a)=0$. The choice of $\rho$ ensures
that $R'$ vanishes at $0$ and at $\pm a$. It is useful to write
\begin{equation}\label{eq:oddres}
 R(t)=L(-t^5+5a^2t^3/3)-w(t)\big(Z(t)-1-Lt\big).
\end{equation}

\begin{lemma}\label{lem:harmonic}
For $d\ge8$ all nonconstant coefficients of $Q,P_0,P$ in
\eqref{eq:zonal} are positive. Moreover
\begin{align}
 \cL(Q/\divi_p)&\ge (I_2/\divi_p)D_2,\label{eq:precoef}\\
 \cL_0,\ \cL &\ge \cH_4+
       \left(\frac6{d+4}-2a^2+\frac{I_2}{\divi_p}\right)D_2
       \ge \half D_4+(I_2/\divi_p)D_2,\qquad
       \cL\lesssim\cL_0 .\label{eq:coef}
\end{align}
Along \eqref{eq:seq}, $I_2/\divi_p\gtrsim k^{-2}$.
\end{lemma}
\begin{proof}
For the even and odd parts $f_e,f_o$ of $f_p$ the interpolation gives
\[
 I_1=f_o(a)/a-a^2 I_3,\quad I_2=f_e'(a)/(2a),\qquad
 I_3=\frac{a f_o'(a)-f_o(a)}{2a^3}.
\]
In $Q$ the first coefficient is
$f_o(a)/a+(2d-2)I_3/(d(d+2))$, and the second is
$I_2+(6/(d+4)-2a^2)r(-1)$. In passing from $P_0$ to $P$ the first
increases by $6\rho/(d(d+2))$ and the third decreases by $\rho$.
By \eqref{eq:Aratio} and the bound on the first atom,
$I_3/\divi_p\ge a(1+a)\ge3\rho$. This controls the increase by
the old first coefficient. Now use \eqref{eq:trfree}.

For the last assertion, if $pa\to0$ then
$\divi_p\sim p^4/24$ by \eqref{eq:law}, bounding $A_j$ between
$(1\pm a)^j\binom{j+3}3$. Also $I_2\sim p^2/2$ by the binomial
formula. For $pa\to z\in(0,\infty)$ we have
\begin{equation}\label{eq:finiteD}
 a^4\divi_p\longrightarrow D(z)=1-\cosh z+\tfrac12 z\sinh z,\quad
 \frac{I_2}{a^2\divi_p}\longrightarrow Q(z)=\frac{z\sinh z}{2D(z)} .
\end{equation}
Indeed $I_0=f_e(a)-a^2 I_2$ and $r(-1)/\divi_p=O(1/k)$ by
\eqref{eq:Aratio} and the first atom. Use $a^4r(0)=1-I_0$.
Finally when $pa\to\infty$, $f'_e(a)/f'_o(a)\to1$ and
$I_2\ge(1-o(1))a I_3$. Thus $I_2/(a^2\divi_p)\ge1-o(1)$.
These estimates give an absolute lower bound by subsequence
selection, since $D(z)>0$ by its power series.
\end{proof}

We distinguish the polynomial $Q$ from the number $Q(z)$ by its
argument when using the latter. A subscript $p$ on $Z,L,R$ will
indicate the degree, with $R_0$ reserved for the untilted residual.

\begin{lemma}\label{lem:ordering}
For every $q\ge p\ge6$ and $-1\le t\le1$,
\[
              L_q\ge L_p,\qquad R_q(t)/L_q\le R_p(t)/L_p .
\]
The second comparison still holds on adding
$\delta\one_{t\ge0}w(t)(Z(t)-1-Lt)$ to each residual, with the same
$0\le\delta\le1$.
\end{lemma}
\begin{proof}
The coefficients $A_i$ are log concave. They are a convolution of
four geometric sequences supported on the nonnegative integers.
The lower triangular Toeplitz matrix of each has nonnegative minors
of order two, by factoring positive row and column scalings from the
matrix of ones on and below the diagonal. This property passes to
products by Cauchy--Binet on finite leading sections. Adjacent minors
give the assertion. Thus the likelihood ratio for $p+1$ against $p$
at $i$ is proportional to $A_{p-3-i}/A_{p-4-i}$, increasing in $i$,
with one new atom at the top. This gives stochastic increase, by the
single sign change in the probability differences. The same applies
to the size-biased law proportional to $i A_{p-4-i}$. The slope
$((1+t)^i-1)/i$ increases in $i$ by convexity, also directly at
$t=-1$. Its expectation under the size-biased law is $(Z-1)/L$.
In $R/L$ this term has coefficient $-w$, and the other terms do not
vary with $p$. Adding the indicated loss leaves the coefficient
nonpositive.
\end{proof}

\section{Matching and moment estimates}\label{sec:budget}

We work under \eqref{eq:seq}. Write $\Delta_j=T_j(X)-n\E z^{\otimes j}$.
By \eqref{eq:pre} and Lemma~\ref{lem:harmonic},
\begin{equation}\label{eq:U}
 U\le(2+o(1))d,\qquad D_2=O(dk^2),\qquad
 \|T_2(X)\|_{\op}=O(d).
\end{equation}
If $k=o(\sqrt d)$ then $T_2(X)=(1+o(1))dI$ in operator order.
For $t\ge0$ we have $Z(t)\ge e^{c k t}$ by \eqref{eq:geomz}.
Since $w(t)\gtrsim t^4$ for $t\ge2a$, the bound on $U$ gives
\begin{equation}\label{eq:cap}
                t_{ij}\le s:=C_0(\log k)/k\qquad(i\ne j)
\end{equation}
for an absolute $C_0$. Here we used $d\le k^3$ eventually.

Fix a sufficiently small absolute $\eta>0$. Include as pairs all
two-element sets of labels with $\|x+y\|^2\le\eta$. They form a
matching, since two partners of one point would have inner product
at least $2(1-\eta/2)^2-1$. Write $E$ for the set of $m$ uncovered
labels. Index the pairs as $(x_i,y_i)$, using pair indices locally,
and set
\begin{equation}\label{eq:pair}
 v_i=x_i+y_i,\quad h_i=\|v_i\|^2,\quad
 p_i=v_i/2,\quad u_i=(x_i-y_i)/2,\qquad g_{ij}=v_i\cdot v_j .
\end{equation}
Thus $p_i\perp u_i$, $\|u_i\|^2=1-h_i/4$. For any collection $I$
of pairs put
\begin{equation}\label{eq:bf}
 H_I=\sum_{i\in I} h_i,\quad B_I=a^2\sum_{i,j\in I}g_{ij}^2,\qquad
 F_I=\sum_{i,j\in I}g_{ij}^4 .
\end{equation}
Write $*$ for the full matching, $H=H_*$, and $\sum'$ for sums on
point contacts omitting both the diagonal and mates. We identify
collections of labels with the corresponding lists of vectors in
moment sums.

\begin{proposition}\label{prop:budget}
For every sufficiently small fixed $\eta>0$,
\begin{equation}\label{eq:budget}
 H+m+\cL_0+\cL+F_*+\sum' w(t)=O_\eta(d).
\end{equation}
Furthermore, with $\gamma_\eta=1-\eta/2$,
\begin{equation}\label{eq:unmatched}
 \fn{T_4(E)}^2=O(m),\qquad
 \sum_{E^2,\off} R(t)\le (\gamma_\eta^2+o(1))m ,
\end{equation}
and the same holds for $R_0$.
\end{proposition}

We start with a weaker estimate. The exact total on distinct labels is
\begin{equation}\label{eq:totalw}
 \sum_{\off} w(t)=n(1-a^4)+D_4-2a^2D_2\ge n(1-a^4)
\end{equation}
by \eqref{eq:trfree}. On every nonmate contact $Z(t)\gtrsim_\eta1/k$
by the first atom in \eqref{eq:law}. Thus $\sum' w=O_\eta(dk)$,
and $m=O_\eta(dk)$ by \eqref{eq:totalw} since a mate accounts for
at most one per label. On a mate $w$ is bounded below and
$Z(-1+h_i/2)\gtrsim h_i/k$. Hence
\begin{equation}\label{eq:weak}
        H=O(dk),\qquad m+\sum' w(t)=O_\eta(dk).
\end{equation}
We prove three estimates to remove the factor $k$.

\subsection{Small pair sums}
Consider any subfamily $I$ with $h_i\le\tau\le\eta$. Denote by $W_I$
the sum of $w$ over all ordered contacts between different pairs of
$I$ and put $Y_I=\sum_{i,j\in I,\ g_{ij}<-8/k}g_{ij}^4$.

\begin{lemma}\label{lem:smallgroup}
We have
\begin{align}
 W_I&\lesssim d+Y_I,\qquad B_I+F_I\lesssim\tau H_I+d+Y_I,\label{eq:smallgroup}\\
 Y_I^2&\lesssim dk(aB_I+d/k+\tau^4 H_I),\qquad B_I\lesssim H_I .
 \label{eq:smallgroup2}
\end{align}
In particular $Y_I\lesssim\sqrt{d(d+H_I)}$ if $\tau=k^{-1/4}$.
\end{lemma}
\begin{proof}
Each of the four contacts between different matched pairs is at
least $-\sqrt\eta-s>-1/2$ by the upper bound on the contact with
the partner. For $g<-8/k$ some contact $t\le g/4$ therefore satisfies
$w(t)Z(t)\gtrsim |g|^3/k$ by \eqref{eq:zlower}. The sum of $|g|^3$
on this tail is $O(dk)$, since each contact determines the two pair
indices. For $g>8a$ off the diagonal some $t\ge g/4$ gives
$w(t)Z(t)\gtrsim g^4(1+kg)$ by the exponential lower bound.
The smaller positive entries contribute at most $C aB_I$ to the
fifth sum, and the diagonal at most $\tau^4 H_I$. Since the complete
fifth sum is the squared norm of a tensor sum, the absolute fifth
sum on the negative side is bounded by the positive sum. Apply
Cauchy--Schwarz on the negative tail to obtain the first bound in
\eqref{eq:smallgroup2}. As $\sum_I v_i v_i^\top\preceq 2T_2(X)$,
its squared Frobenius norm is at most $Cd H_I$. This proves the
second bound and the assertion on $Y_I$.

Each contact $t\ge-20/k$ contributes $O(w(t)Z(t))$ to $W_I$.
If $t<-20/k$, either another contact in the same square is at least
$|t|/6$, paying for $w(t)$ up to a constant, or $g\le-|t|/2<-8/k$.
This proves the estimate for $W_I$. Also $F_I\lesssim B_I+d+Y_I+
\tau^3 H_I$. Indeed entries $|g|\le8a$ cost $O(B_I)$, and above
this threshold off the diagonal, a contact of magnitude at least
$|g|/4$ gives $g^4\lesssim w(t)$.

For the improved bound on $B_I$ form
\[
 J_i=x_i x_i^\top-y_i y_i^\top=v_i u_i^\top+u_i v_i^\top,\qquad
 \cJ_I=\sum_{i\in I} J_i\otimes J_i .
\]
We view $J_i\otimes J_i$ as the positive rank-one operator on
matrices, with the Frobenius inner product. Contracting two crossed
indices of $\cJ_I$ gives $\sum_I J_i^2$ with norm loss at most
$\sqrt d$. Since $J_i^2=(1-h_i/4)v_i v_i^\top+h_i u_i u_i^\top$,
\begin{equation}\label{eq:partial}
 (1-\eta/4)^2 B_I\le\fn{\cJ_I}^2
 =\sum_{i,j\in I}\ip{J_i}{J_j}^2\lesssim\tau H_I+W_I .
\end{equation}
The diagonal uses $\fn{J_i}^2\le2h_i$. Off the diagonal the inner
product is the signed sum of the four $t^2-a^2$ with signs
$+,-,-,+$. This proves the lemma.
\end{proof}

\subsection{A projection estimate}
Suppose unit vectors have off-diagonal inner products at most
$0<\sigma\le1$. For a unit direction choose a subset with projections of
the same sign and absolute values $q_j\ge D\sqrt\sigma$, $D>1$.
Taking the squared norm of the sum with weights $q_j$ gives
\begin{equation}\label{eq:project}
  \left(\sum q_j^2\right)^2
   \le(1-\sigma)\sum q_j^2+\sigma(\sum q_j)^2,\qquad
  \sum q_j^2\le\frac{1-\sigma}{1-D^{-2}} .
\end{equation}
The last inequality uses $D\sqrt\sigma\sum q_j\le\sum q_j^2$.
Without a lower cutoff, on a list of $M_0$ vectors the same argument
bounds the squared sum of the projections, allowing both signs,
by $2(1+\sigma M_0)$.

Take a group of $M_0$ vectors $v_i$ in a bin $b/2<h_i\le b$, with
$s=o(b)$, or take $E$ with $b=1$, using $g$ for the relevant Gram
entries. The off-diagonal upper bound on $g$ is $4s$. Denote by
$S_j$ the sum of $|g|^j$ including the diagonal. As in
Lemma~\ref{lem:smallgroup}, each off-diagonal $g>8a$ satisfies
$k^2 g^6\lesssim w(t)Z(t)$ for an underlying positive contact.
Tensor positivity and Cauchy--Schwarz now give
\begin{align}
 \sum_{\off,\ g>0} g^6 &\lesssim d/k^2+a^6 M_0^2, \notag\\
 S_3&\lesssim M_0(b^3+\sqrt d/k+a^3 M_0).\label{eq:bin3}
\end{align}
One also has the elementary bound
$S_3\lesssim M_0 b^3+s^3 M_0^2$.
After normalization the cap is at most $\sigma=8s/b$. In each row
the entries whose normalized magnitude exceeds $2\sqrt\sigma$
cost $O(b^4)$ in fourth powers by \eqref{eq:project}.
The others cost at most $C\sqrt{sb}\,S_3$ in total. In particular
\begin{equation}\label{eq:bin4}
 S_4\lesssim b^4 M_0+\sqrt{sb}\,M_0
       \min\{\sqrt d/k+a^3 M_0,\ s^3 M_0\}.
\end{equation}
We used $\sqrt{sb}\,b^3\le b^4$ eventually.

This proves \eqref{eq:unmatched}. Indeed at $b=1$ the shallow
entries cost $o(m)$ since $\sqrt{sd}/k=o(1)$ and
$a^3m=O_\eta(k/\sqrt d)=O_\eta(1)$. Of the deeper entries, those
up to $\sigma^{1/4}$ in magnitude cost $O(\sqrt\sigma)$ per row.
For the remaining ones the sum of squares is at most $1+o(1)$
by \eqref{eq:project}, and the maximum magnitude is at most
$\gamma_\eta$. Therefore the off-diagonal fourth sum is at most
$(\gamma_\eta^2+o(1))m$. We have $R_0(t)\le t^4+a^4$,
$a^4m=o(1)$, and by H\"older the tilt costs at most
\[
 C \sum_{E^2}\left(a|t|^3+a^3|t|\right)
 \lesssim m\big[(a^4m)^{1/4}+(a^4m)^{3/4}\big]=o(m).
\]

For later use the elementary term in \eqref{eq:bin4}, summed on
any family $J$ with $\theta\le h_i\le\eta$ and $s=o(\theta)$, gives
\begin{equation}\label{eq:dyad}
       \sqrt{F_J}\le C\eta^{3/2}\sqrt{H_J}
                  +C s^{7/4}\theta^{-3/4}H_J .
\end{equation}
Indeed $\sqrt{F_J}$ is a fourth tensor norm. Sum the square roots of
\eqref{eq:bin4} over dyadic bins, with $b M_0$ at most twice the
mass of the bin. For the first term use Cauchy--Schwarz and the
geometric sum of $b^3$.

\subsection{A frame from the small pairs}
For the proof of Proposition~\ref{prop:budget} set
$\theta=k^{-1/4}$ and split the pairs as $S=\{h_i\le\theta\}$ and
$J=\{h_i>\theta\}$. We need the estimate
\begin{equation}\label{eq:largeJ}
       \sqrt{F_J}\le (C\eta^{3/2}+o(1))\sqrt{H_J}
\end{equation}
with an absolute $C$.

If $d\le k^{8/3}$, use the first term of the minimum in
\eqref{eq:bin4}. In a bin with $b\ge\theta$ the ratios to $bM_0$
of the two errors are at most
\[
 C\sqrt{s/b}\,\sqrt d/k,\qquad
 C_\eta \sqrt{s}\,b^{-3/2} k/\sqrt d
\]
by \eqref{eq:weak}. Their maxima are
$O(k^{-1/24}\sqrt{\log k})$ and
$O_\eta(k^{-1/8}\sqrt{\log k})$ respectively. Their square roots
sum geometrically to $o(1)$, proving \eqref{eq:largeJ}.

Suppose instead that $d>k^{8/3}$. Let $Y$ be the endpoints of the
pairs in $S$ and $V$ the remaining labels. By \eqref{eq:weak},
$|V|=O_\eta(d k^{5/4})=o(d^{3/2})$. The positive off-diagonal
fourth sum in $V$ is $O(d+a^4|V|^2)=O(d)$ by \eqref{eq:U}.
Consequently the matrix of positive off-diagonal inner products in
$V$ has squared Frobenius norm $O(|V|\sqrt d)=o(d^2)$. The Gram
matrix of $V$ is thus bounded above by $o(d)$ in quadratic form on
nonnegative unit vectors. Splitting arbitrary coefficients into
positive and negative parts and using the triangle inequality gives
$\|T_2(V)\|_{\op}=o(d)$. Hence
\begin{equation}\label{eq:cleanlower}
                  T_2(Y)\succeq(1-o(1))d I.
\end{equation}

For $y\in Y$ put $y^\circ=yy^\top-I/d$. In the Gram matrix of these
traceless squares the diagonal and mate blocks alone have operator
norm at most two. The remaining squared Frobenius norm is $W_S$.
Write $A_+$ for the positive spectral part of a symmetric operator.
By min-max and equality of the positive spectra of the two Gram
operators,
\[
 \left\|\left(\sum_{y\in Y}y^\circ\otimes y^\circ-2 I\right)_+
             \right\|_{\mathrm F}\le\sqrt{W_S}.
\]
Thus for any subfamily $I'$ of matched pairs,
\begin{equation}\label{eq:cleanupper}
 \sum_{i\in I',\,y\in Y}(v_i\cdot y)^4
     \lesssim \eta H_{I'} +\sqrt{F_{I'} W_S}.
\end{equation}
To see this, expand $(v_i\cdot y)^2=\ip{v_i v_i^\top}{y^\circ}+h_i/d$
and bound the square by twice the sum of the squares. Test the
preceding operator estimate by $\sum_{i\in I'}v_i^{\otimes4}$, a
positive operator of trace $\sum h_i^2$ and norm $\sqrt{F_{I'}}$
in Frobenius norm.

For any two contacts $t,u$,
\begin{equation}\label{eq:cleanpoint}
       a^2(t+u)^2\lesssim(t+u)^4+w(t)Z(t)+w(u)Z(u).
\end{equation}
Only $|t+u|<a$ needs checking. If one is below $-3a$ the other
exceeds $2a$ and pays for $a^4$. Otherwise use
$Z(t),Z(u)\gtrsim1$ by \eqref{eq:zlower}, and
$w(t)\ge a^2(|t|-a)^2$. For opposite signs this suffices, and
for like signs one magnitude is at most $a/2$.
Apply \eqref{eq:cleanpoint} between a pair in $I'$ and a point of
$Y$, omitting the two labels of that pair. The omission in the
quadratic term costs at most $O(a^2\eta H_{I'})$.
Equations \eqref{eq:cleanlower}--\eqref{eq:cleanupper} give
\begin{equation}\label{eq:boot}
             H_{I'}\lesssim d+\eta H_{I'}+
                              \sqrt{F_{I'}(d+Y_S)} .
\end{equation}
The constants here are absolute. Apply this first to $S$. If
$H_S/d\to\infty$, both $Y_S$ and $F_S$ are $o(H_S)$ by
Lemma~\ref{lem:smallgroup}, impossible for small fixed $\eta$.
Thus $H_S+Y_S+F_S=O_\eta(d)$. Next apply \eqref{eq:boot} to $J$
using \eqref{eq:dyad}. Since
$s^{7/2}\theta^{-3/2}d=O(k^{-1/8}(\log k)^{7/2})=o(1)$,
the linear error is absorbed and $H_J=O_\eta(d)$.
Equation \eqref{eq:dyad} now gives \eqref{eq:largeJ}.

\begin{proof}[Conclusion of Proposition~\ref{prop:budget}]
Use the untilted comparison \eqref{eq:tilted}. The mates of each
pair together contribute at most
$2w(-1)-(4-O(\eta+a^2))h_i$ by direct expansion and $Z\ge0$.
The uncovered labels satisfy \eqref{eq:unmatched}.
The total $R_0$ between different pairs is at most $C(d+F_*)$
by the contact split used for $W_I$ in Lemma~\ref{lem:smallgroup}.
On contacts from pairs to $E$ it is at most
\[
 C\left(d+\sum_{i\in *,\,y\in E}(v_i\cdot y)^4\right)
 \lesssim d+\sqrt{F_* m}.
\]
Indeed a contact below $-20/k$ either has a partner contact above
half its magnitude or their sum has magnitude at least half as
large. Include both orientations by doubling the bound.

Write $N=H+m$. If $N/d\to\infty$, Lemma~\ref{lem:smallgroup} gives
$F_S=o(N)$, so that
$\sqrt{F_*}\le C\eta^{3/2}\sqrt H+o(\sqrt N)$ by \eqref{eq:largeJ}.
The above interaction costs sum to at most
$C\eta(H+\eta m)+o(N)$ by Young's inequality. Therefore
\[
 e_p\ge \cL_0+(4-O(\eta))H+
              (1-\gamma_\eta^2-O(\eta^2))m-o(N),
\]
contradicting \eqref{eq:seq}. Hence $N=O_\eta(d)$.
The same estimates now give $F_*=O_\eta(d)$ and
$\cL_0=O_\eta(d)$. Use \eqref{eq:coef} and subtract the mates from
\eqref{eq:totalw} to finish.
\end{proof}

\section{Residuals on the two scales}\label{sec:scales}

\subsection{Positive finite parameters}
For $0<z<\infty$ let $D(z),Q(z)$ be as in \eqref{eq:finiteD}, and put
\begin{gather}
 G(z)=\frac{z\cosh z-\sinh z}{2D(z)},\qquad
 \ell_z=G(z)+\frac{z-\sinh z}{D(z)},\qquad J(z)=G(z)-\ell_z/3 ,
 \label{eq:limits}\\
 \mathcal R_z(x)=x^4+(Q(z)-2)x^2+J(z)x^3-
                           \frac{e^{zx}-1-zx}{D(z)} .\label{eq:rz}
\end{gather}
For $pa\to z$ we have, on compact subsets and with any fixed
number of derivatives,
\begin{equation}\label{eq:conv}
    aL\longrightarrow\ell_z,\qquad a^{-4}R(ax)\longrightarrow
           \mathcal R_z(x).
\end{equation}
Indeed $(1+ax)^p\to e^{zx}$ with its derivatives. The scaled
interpolant $I(ax)$ converges to the corresponding cubic at $\pm1$,
with quadratic and cubic coefficients $D(z)Q(z)$ and $D(z)G(z)$.
The function $Z(ax)$ converges with derivatives to a function
$\mathcal Z_z(x)$ by the integral Taylor formula at the double nodes.
More explicitly, subtract the limiting interpolant, divide by
$D(z)(x^2-1)^2$, and use $r(-1)/\divi_p=o(1)$. Taking the derivative
at zero gives the formula for $\ell_z$, then \eqref{eq:rz} follows
from the tilt. In particular
\begin{equation}\label{eq:rz-alt}
 \mathcal R_z(x)=(x^2-1)^2(1-\mathcal Z_z(x))
                          -\frac{\ell_z}3(x^3-3x).
\end{equation}
By \eqref{eq:geomz} the limit transform satisfies
$\mathcal Z_z(x)\ge e^{\ell_z x}$, with $\ell_z>0$. Direct substitution
gives $3J(z)=z(Q(z)-1)$.

We set $\ell_\infty=Q(\infty)=1$. When $pa\to\infty$ we only use
$aL\to1$ from \eqref{eq:L}, and
$\liminf I_2/(a^2\divi_p)\ge1$ from Lemma~\ref{lem:harmonic}.
By Lemma~\ref{lem:ordering}, $\ell_z$ is nondecreasing.
The function $Q(z)$ decreases to 1. Indeed
\[
 D(z)=\sum_{j\ge2}(j-1)\frac{z^{2j}}{(2j)!},
\]
so $Q(z)$ is a decreasing term $z^2/(2D(z))$ plus the weighted
mean of $j/(j-1)$ with the displayed weights. Increasing $z$
shifts these weights toward higher indices.

\subsection{The small parameter}
When $pa\to0$ write $\beta=pa$, and use
\[
 \Pow_p(x)=p^4 R(x/p),\qquad l_p=L/p,\qquad
 W_p(x)=Z(x/p)-1-l_p x .
\]
Then
\begin{align}
 \Pow_p(x)&=l_p(-x^5+5\beta^2x^3/3)-(x^2-\beta^2)^2 W_p(x),
       \label{eq:gsmall}\\
 \Pow_p(x)&\longrightarrow x^4-24 g(x),\quad
              g(x)=e^x-1-x-x^2/2-x^3/6,\label{eq:glimit}\\
 l_p&\longrightarrow1/5,\qquad W_p''(0)\longrightarrow1/15 .\notag
\end{align}
In fact the law of $K/p$ in \eqref{eq:law} converges by Riemann
sums to the density $4(1-u)^3$ on $[0,1]$, since
$A_j=(1+o(1))\binom{j+3}3$ uniformly up to $p$. Its exponential
transform is $24g(x)/x^4$ by Taylor's integral remainder.
Thus $Z(x/p)$ converges to that transform with derivatives on
compacts, proving the assertions. In particular
$W_p(x)=(1/30+o(1))x^2$ when $x\to0$, uniformly also at zero.

Both scalings have a useful one-sided bound. With $q=p$ in
\eqref{eq:glimit}, or $q=1/a$ when $pa$ stays bounded below,
\begin{equation}\label{eq:polytail}
       q^4 R(x/q)\le C(1+|x|^4)-(x^2-q^2a^2)^2 Z(x/q).
\end{equation}
It holds on the actual domain $|x|\le q$ by the original formula
for $R$, since $qa$ and $L/q$ are bounded. At $x\ge0$ the final
factor $Z(x/q)$ is at least $e^{c x}$, with $c>0$ depending only on
the lower bound for $pa$ in the second case.

\section{Estimates involving a single pair}\label{sec:pairs}

\subsection{Tensor estimates valid for every matching}
For the moment let the matching be arbitrary with all $h_i\le2$.
Write $\cJ_I$ as in \eqref{eq:partial}, and
$F_I$ as in \eqref{eq:bf}. No cap is required. For any subfamily $I$,
\begin{align}
 \sum_{i\in I,\,y\in X}(v_i\cdot y)^4
    &\le 3\sum_I h_i^2+\sqrt{F_I D_4},
           & F_I&\lesssim \sum_I h_i^2+D_4 ,\label{eq:festi}\\
 \fn{\cJ_I}^2+\ip{\cJ_I}{T_4(X)}
    &\lesssim H_I+D_4, & B_I&\lesssim H_I+D_4 .\label{eq:jesti}
\end{align}
For the first line test the fourth tensor against
$\sum_I v_i^{\otimes4}$. The sum on the left is at least $F_I/8$
by $(t+u)^4\le8(t^4+u^4)$. For the second line use
$0\preceq\cJ_I\preceq2T_4(X)$ as operators in two matrix slots,
$\tr\cJ_I\le2H_I$, and the fact that the uniform fourth tensor
multiplied by $n$ acts by 2 on traceless symmetric matrices.
It follows that
\[
 \fn{\cJ_I}^2\le2\ip{\cJ_I}{T_4(X)}
    \le4\tr\cJ_I+2\sqrt{D_4}\fn{\cJ_I}.
\]
The first inequality in \eqref{eq:partial} only needs $h_i\le2$
if $1-\eta/4$ is replaced by $1/2$. This proves \eqref{eq:jesti}.
We also have
\begin{equation}\label{eq:secondrow}
 a^2\sum_{i\in I,\,y\in X}(v_i\cdot y)^2
       \le(1+2a^2)H_I+\sqrt{B_I}\,a\sqrt{D_2}
\end{equation}
by testing $\Delta_2$ against $\sum_I v_i v_i^\top$.

\subsection{A bound uniform in the power}
For $p\ge6$ define a nonnegative function
\begin{equation}\label{eq:psi}
 \Psi_p(t)=(1+t)w(t)
 \begin{cases}
    Z(t)-1-Lt,&t\ge0,\\
    \min(1,L^2t^2),&t<0 .
 \end{cases}
\end{equation}

\begin{lemma}\label{lem:uniformpair}
There are absolute $\delta,C>0$ such that for $d\ge225$, $p\ge6$,
$t,u\in[-1,1]$, and $R^+=R+\delta\Psi_p$, one has
\begin{align}
 R^+(t)&\le C(t^4+a^4),\label{eq:Rplus}\\
 R^+(t)+R^+(u)&\le C(t+u)^2\big((t+u)^2+(t-u)^2+a^2\big).
 \label{eq:pairall}
\end{align}
Under \eqref{eq:seq} with $pa\to0$, the latter upper bound may be
replaced by $C(t+u)^2((t+u)^2+p^{-2})$.
\end{lemma}
\begin{proof}
By \eqref{eq:L}, $L\ge10/9$ and $aL\le2$. Write $x=Lt$, $y=Lu$,
$b=aL$, $s_0=x+y$ and $v=(x-y)/2$. For bounded $|x|\le K_0$,
\[
 Z(x/L)-1-x\ge (1+x/L)^L-1-x\ge c_{K_0}x^2
\]
on the domain $x\ge-L$. Divide by $x^2$ and use continuity also
at $x=0$ and $1/L=0$. For $x\le-2$ the same left side is at least
$|x|-1$. Thus in \eqref{eq:oddres} the added term uses at most half
the convex remainder for sufficiently small absolute $\delta$.
Formula \eqref{eq:Rplus} follows directly from the untilted formula
and $\rho=O(a)$, dropping a nonpositive term on the positive half
after retaining $\delta\Psi_p$.

For bounded $x,y$ the negative contributions in $L^4 R^+$ together
dominate a constant times the square of
\[
 V=\tfrac12[x(x^2-b^2)-y(y^2-b^2)]
        =v(v^2-b^2+3s_0^2/4).
\]
The odd polynomials in \eqref{eq:oddres} sum after scaling to
$-5s_0 v V+O(|s_0|^3(v^2+b^2+s_0^2))$. Complete the square in $V$.
If $\max(|x|,|y|)$ is large, either $|s_0|$ is at least half this
maximum and \eqref{eq:Rplus} suffices, or one argument is positive
and comparable to the maximum. Its contribution is then at most
a negative constant times its fifth power by $Z(x/L)\ge1+x$ for
$x\ge0$, dominating the fourth-power bound for the other term.
This proves \eqref{eq:pairall}. In the small-parameter case
$L\asymp p$ and on the bounded range $|t-u|=O(1/p)$, giving the
last assertion as well.
\end{proof}

\begin{proposition}\label{prop:retained}
For all $d\ge225,\ p\ge6$, one has
\begin{equation}\label{eq:retained}
 e_p\ge\cL+\delta\sum_{\off}\Psi_p(t)-C M,\qquad e_p\ge-C B_X .
\end{equation}
\end{proposition}
\begin{proof}
Use a minimizing matching in \eqref{eq:geom}. A positive matched
inner product would be improved by dropping the edge, so $h_i\le2$.
Each mate contributes $R^+(-1+h_i/2)\le R(-1)+C h_i$ by
$0\le Z(t)\le1+t$ at $t\le0$. Also $R(-1)\ge0$. Apply
\eqref{eq:pairall} to each pair against all labels other than
its two endpoints, and a second time against $E$ for the reverse
orientation. The terms on the right are nonnegative and can be
summed over all labels. The quartic and quadratic sums are
$O(H+D_4)$ by \eqref{eq:festi}--\eqref{eq:secondrow}
and \eqref{eq:trfree}. The mixed product
$(t+u)^2(t-u)^2$ is $\ip{J_i}{yy^\top}^2$ and is covered by
\eqref{eq:jesti}. Inside $E$ use \eqref{eq:Rplus} and
\[
 \fn{T_4(E)}^2\le\ip{T_4(E)}{T_4(X)}
       \le3m+\sqrt{D_4}\fn{T_4(E)},\qquad a^4 m^2\lesssim m.
\]
Together with \eqref{eq:tilted} this proves the first assertion.
The second follows also using $e_p\ge-(2d-2)n a^4$
from \eqref{eq:pre}.
\end{proof}

\subsection{The sharper estimate at positive parameters}
The following supporting inequality supplies the strict margin
needed near opposite contacts. We give the proof in
Appendix~\ref{app:tangent}.
\begin{lemma}\label{lem:leg}
Let $F(x)=(\cosh\sqrt x-1)/x$ for $x\ge0$, with $F(0)=1/2$.
For $x,x_0\ge0$ and real $y$,
\begin{equation}\label{eq:leg}
 e^y F(x)\ge (1+y)F(x_0)+F'(x_0)(x-x_0-3y^2/2).
\end{equation}
In particular for $z>0$,
\begin{equation}\label{eq:leg2}
 \frac{\mathcal R_z(b+r)+\mathcal R_z(b-r)}2
                   \le \mathcal R_z(b)+\tfrac{15}{2}b^2r^2 .
\end{equation}
\end{lemma}

\begin{lemma}\label{lem:positivepair}
Along \eqref{eq:seq} with $z\in(0,\infty]$ there exist
$A_0<4$, $\delta_0>0$ and $C<\infty$ depending only on $z$ such that
eventually for $t,u\in[-1,1]$ one has
\begin{equation}\label{eq:positivepair}
 R(t)+R(u)+\delta_0\big(P^+(t)+P^+(u)\big)
       \le A_0 a^2(t+u)^2+C(t+u)^4,\qquad
 P^+(t)=\one_{t\ge0} w(t)(Z(t)-1-Lt).
\end{equation}
\end{lemma}
\begin{proof}
First take $0<z<\infty$ and any $15/4<A_0<4$.
Write $t=a(b+r)$, $u=a(b-r)$, and divide by $a^4$.
On compact sets the sum of the two residuals converges in $C^2$
by \eqref{eq:conv}. On $b=0$ its limit is
\[
       (r^2-1)^2(2-\mathcal Z_z(r)-\mathcal Z_z(-r)),
\]
strictly negative except at $0,\pm1$ by \eqref{eq:rz-alt}.
Near zero the individual residuals are nonpositive even after
adding a small fixed multiple of $P^+$, since
$\mathcal R_z''(0)\le-\ell_z^2<0$ and the scaled loss is $O(x^2)$
near the scaled contact $x=0$.

At $(b,r)=(0,1)$ the sum and its first derivatives vanish exactly,
including before passage to the limit. The quadratic part in the
pure $r$ direction is strictly negative by the preceding display.
By \eqref{eq:leg2} its value in every direction is at most $15b^2$,
using $\mathcal R_z(b)\le0$ locally. Thus after subtracting
$4A_0 b^2$ the quadratic form is negative definite. This persists
on a fixed neighborhood for all large indices and a small positive
$\delta_0$, since the loss at the positive node has a double zero.
The other node follows by reflection of $r$. On the remainder of
a compact box the strict sign near $b=0$ and an enlarged $C$ away
from that line give \eqref{eq:positivepair}. One can choose the
box first, because at unbounded arguments the alternative in
Lemma~\ref{lem:uniformpair} applies uniformly with $aL$ bounded
away from zero. In particular the negative side retains a fourth
power upper bound.

For $z=\infty$ use $p_*=\lfloor32/a\rfloor$.
The explicit formula \eqref{eq:limits} gives $\ell_{32}>.96$.
Use the finite result there with $15/4<A_*<4\ell_{32}$.
Lemma~\ref{lem:ordering} transfers it to $p$ with multiplier
$L_p/L_{p_*}\to1/\ell_{32}$. The resulting coefficient of the
quadratic term stays below four.
\end{proof}

We will repeatedly use two consequences of these estimates for the
matching of Section~\ref{sec:budget}. Each own pair satisfies
\begin{equation}\label{eq:mate}
 2R(-1+h_i/2)\le 2R(-1)-(4-O(\eta+a))h_i,\qquad R(-1)=1+O(a)
\end{equation}
by expanding $w$, dropping $-wZ$ and using $\rho=O(a)$.
For any matching, $\mathcal L+H+m\ge B_X/2$ by
\eqref{eq:coef}. Thus the permitted upper error in \eqref{eq:seq}
is $o(\cL+H+m)$.

\section{Two completions in the fourth harmonic}\label{sec:mixed}

We use a subfamily $S$ of matched pairs such that
\begin{equation}\label{eq:smallset}
 \max_{i\in S}h_i=o(1),\qquad
     \|T_2(V)\|_{\op}=o(d),
\end{equation}
where $V$ is the set of all point labels outside these pairs.
Assume the bounds of Proposition~\ref{prop:budget}.
For indices $i,j\in S$ define the \emph{unscaled} variables
\begin{equation}\label{eq:square}
 b=p_i\cdot p_j,\quad c=u_i\cdot p_j,\quad
 e=p_i\cdot u_j,\quad r=u_i\cdot u_j,\qquad
 t=b+\sigma c+\tau e+\sigma\tau r .
\end{equation}
The bar over a function of $t$ denotes the mean over independent
uniform signs $\sigma,\tau$. Summation over squares is over
\emph{ordered} pair indices. Thus $4\sum_{i\ne j}\av{R(t)}$
is the corresponding sum on distinct point contacts.

For fixed $\lambda,\nu\ge0$, set $k_0=2\nu-\nu^2/6$ and define
\begin{align}
 \Pi_a={}&(2\lambda-\lambda^2)b^4+\lambda(c^4+e^4)
      +(6\lambda+\nu-\lambda\nu)b^2(c^2+e^2)\notag\\
   &+k_0\big[b^2(r^2-a^2)+4bcer+c^2e^2\big]
          +\nu(c^2+e^2)(r^2-a^2).\label{eq:pi}
\end{align}
For the special choice
\begin{equation}\label{eq:special}
 0\le w_0\le1,\qquad \lambda=1-w_0^2,\qquad \nu=6(1-w_0)
\end{equation}
we allow a further parameter $\theta\ge0$ and write
\begin{equation}\label{eq:piplus}
 \Pi_a^+=\Pi_a+
    2\theta b^2\big[r^2-a^2+w_0(c^2+e^2)+w_0^2 b^2\big]-\theta^2 b^4 .
\end{equation}
In the absence of this further parameter $\Pi_a^+$ means $\Pi_a$.

\begin{proposition}\label{prop:mixed}
With these conventions,
\begin{equation}\label{eq:mixed}
       \frac14\cH_4\ \ge\ \sum_{i\ne j\in S}\Pi_a^+(b,c,e,r)
                            -o(H+\cL).
\end{equation}
In particular the second harmonic in \eqref{eq:coef} is still
available in full.
\end{proposition}

\begin{proof}
Let $\mathsf H$ denote projection onto symmetric traceless tensors
of order four. For symmetric tensors $U,W$, tracing a pair of
indices is denoted by $\tr$. We use
\begin{equation}\label{eq:proj}
 \ip{\mathsf H U}{\mathsf H W}=\ip{U}{W}
 -\frac6{d+4}\ip{\tr U}{\tr W}
 +\frac3{(d+2)(d+4)}\tr^2 U\,\tr^2 W .
\end{equation}
Indeed subtract the sum of the six placements of $I\otimes\tr W$
divided by $d+4$ from $W$, and add the three placements of
$I\otimes I$ times $\tr^2 W/((d+2)(d+4))$. The result has zero
trace and the correction is orthogonal to every traceless symmetric
tensor. In particular $\fn{\mathsf H T_4(X)}^2=\cH_4$.

\smallskip\noindent\emph{The first square.}
Let $\sym$ mean the average over all placements, and set
\begin{gather*}
 \Lambda_0=\sum_S p_i^{\otimes4},\qquad
 \Lambda_1=\sum_S\sym(p_i^{\otimes2}\otimes u_i^{\otimes2}),\qquad
 \Lambda_2=\sum_S u_i^{\otimes4},\\
 Y=\lambda\Lambda_0+\nu\Lambda_1,\qquad
 \Gamma=\sum_S p_i p_i^\top,\qquad W=T_4(X)/2-Y .
\end{gather*}
Completing the square gives
\begin{equation}\label{eq:comp1}
 \cH_4/4=\ip{\mathsf H Y}{\mathsf H T_4(X)}
               -\fn{\mathsf H Y}^2+\fn{\mathsf H W}^2 .
\end{equation}
In the unprojected first two terms one may discard $T_4(V)$
from $T_4(X)$ since $Y$ is nonnegative on fourth powers.
The remaining tensor is $2(\Lambda_0+6\Lambda_1+\Lambda_2)$.
Expanding gives the lower bound
\begin{align*}
 &(2\lambda-\lambda^2)\fn{\Lambda_0}^2+
     2(6\lambda+\nu-\lambda\nu)\ip{\Lambda_0}{\Lambda_1}
         +2\lambda\ip{\Lambda_0}{\Lambda_2}\\
 &\hspace{15mm}+(12\nu-\nu^2)\fn{\Lambda_1}^2
         +2\nu\ip{\Lambda_1}{\Lambda_2}.
\end{align*}
The first line sums the first line of \eqref{eq:pi}, by symmetry
under $i\leftrightarrow j$. In the second line use
\[
 \fn{\Lambda_1}^2=\tfrac16\sum_{S^2}(b^2r^2+4bcer+c^2e^2),\qquad
 \ip{\Lambda_1}{\Lambda_2}=\tfrac12\sum_{S^2}(c^2+e^2)r^2 .
\]
These follow by counting the overlaps of two choices of two slots.

\smallskip\noindent\emph{Trace corrections.}
Since $p_i\perp u_i$,
\[
 \tr\Lambda_1=\tfrac16\sum_S
          (\|u_i\|^2p_i p_i^\top+\|p_i\|^2u_i u_i^\top).
\]
Thus $\tr Y=(\nu/6)\Gamma+E_0$ with
$\fn{E_0}=o(\sqrt{dH})$, while
$\tr^2Y=(\nu/3)\tr\Gamma+o(H)$. For the norm bound, the terms
involving $\|p_i\|^2p_i p_i^\top$ sum to a matrix of trace $o(H)$.
The sum of $\|p_i\|^2u_i u_i^\top$ has trace $O(H)$ and operator
norm $o(d)$ by \eqref{eq:smallset} and \eqref{eq:U}. Also
$H=O_\eta(d)$. Splitting $T_2(X)=(d+2)I+\Delta_2$ in
\eqref{eq:proj} gives
\begin{align*}
 -\frac6{d+4}\ip{\tr Y}{T_2(X)}
       +\frac{3n}{(d+2)(d+4)}\tr^2Y
 &= -3\tr^2Y-\frac6{d+4}\ip{\tr Y}{\Delta_2}\\
 &= -\nu a^2\ip{\Gamma}{T_2(X)}+o(H+\cL).
\end{align*}
Here $a^2D_2=O(\cL)$ and $a^2\fn{E_0}\sqrt{D_2}=o(H+\cL)$.
Deleting $V$ from this last pairing costs $o(H)$, giving
$-\nu a^2\sum_{S^2}(2b^2+c^2+e^2)$. The trace correction from
$-\fn{\mathsf H Y}^2$ is
$(\nu^2/6)a^2\fn{\Gamma}^2+o(H)$, since
$\fn{\Gamma}\le H/4$ and $H^2/d^2=o(H)$. This yields exactly
the remaining terms of \eqref{eq:pi}. Diagonal terms can be
discarded with error $o(H)$, since $c=e=0$, $|r|\le1$ and
$\sum_S h_i^2=o(H)$.

\smallskip\noindent\emph{The second square.}
For \eqref{eq:special} let $L_i=u_i u_i^\top+w_0 p_i p_i^\top$ and
$J_i'=u_i p_i^\top+p_i u_i^\top$. As an operator on symmetric
matrices, the residual in \eqref{eq:comp1} before projection is
\begin{equation}\label{eq:comp2}
 W=\sum_S(L_i\otimes L_i+w_0 J_i'\otimes J_i')+\tfrac12 T_4(V).
\end{equation}
The two products supply all six placements of the mixed tensor.
Compress $\mathsf H W$ to traceless symmetric matrices in both
slots. The result dominates
\[
          \sum_{i\in S} L_i^\circ\otimes L_i^\circ-C I,\qquad
          L_i^\circ=L_i-\tr(L_i)I/d .
\]
In fact $0\preceq\tr W\preceq T_2(X)$ by the trace formula above,
so $\|\tr W\|_{\op}=O(d)$ and $\tr^2 W=O(d^2)$. In the explicit
projection formula the identity terms contained in one matrix slot
vanish, while the crossed terms act by left or right multiplication
with norm $O(1)$ after their denominators are included.

Let $G_{ij}=\ip{L_i^\circ}{L_j^\circ}$ and
$B_{ij}=(p_i\cdot p_j)^2$. The column Gram identity, min-max, and
$B\succeq0$ give
\[
   \fn{\mathsf H W}^2\ge\fn{(G-CI)_+}^2
       \ge 2\theta\ip{G-CI}{B}-\theta^2\fn{B}^2.
\]
Since $\tr L_i\le1$, we have
$G_{ij}\ge r^2+w_0(c^2+e^2)+w_0^2b^2-a^2$.
Also $\tr B=o(H)$ and the diagonal terms have total size $o(H)$.
This gives exactly \eqref{eq:piplus}.
\end{proof}

A final identity records the quadratic terms. Put
$\Gamma=\sum_{i\in S}p_i p_i^\top$ as above. For any $A>0$ and
real $\kappa$, using \eqref{eq:secondrow} and the full sum over
$S^2$ gives
\begin{equation}\label{eq:quad}
 \begin{split}
 4a^2\sum_{i\ne j\in S}[\kappa b^2+A(c^2+e^2)]
   &\le A(1+2a^2)H_S+A\sqrt{B_S}\,a\sqrt{D_2}\\
   &\quad +\tfrac14(\kappa-2A)B_S+o(H).
 \end{split}
\end{equation}
Indeed $\sum_{S^2}(2b^2+c^2+e^2)=\ip{\Gamma}{T_2(X\setminus V)}$
and $16a^2\sum_{S^2}b^2=B_S$. The missing diagonal in the latter
sum costs $o(H)$. This identity accounts for both orientations.

\section{The scalar comparisons}\label{sec:targets}

The following inequalities are the computer-assisted inputs to our
proof. We give their full reductions and verification in
Appendices~\ref{app:small}--\ref{app:replay}. The variables in this
section are arbitrary real numbers. For $t=b+\sigma c+\tau e+
\sigma\tau r$ write
\[
       S_2=\av{t^2}=b^2+c^2+e^2+r^2,\qquad
       \mathcal B(b,c,e,r)=\frac{2|1-S_2|}{\sqrt{2+\sqrt{S_2}-b}}.
\]
Use $\Pi_1^+$ for \eqref{eq:piplus} evaluated with $a=1$.
We allow a polynomial $P_{\rm odd}$ equal to any nonnegative linear
combination of nine generators. The first eight are
\begin{equation}\label{eq:oddlist}
 \begin{gathered}
 b(r^2-1),\quad b(r^2-1)+2cer,\quad b^3,\quad b^3(r^2-1),\\
 b^5,\quad b^3r^2+3b^2cer,\quad b^5(r^2-1),\quad b^7 ,
 \end{gathered}
\end{equation}
and the ninth is
\begin{equation}\label{eq:fifth}
    P_5=\tfrac15 b^5+\tfrac25(b^3r^2+6b^2cer+3bc^2e^2).
\end{equation}

\begin{proposition}\label{prop:scalar}
For each $0<z\le\infty$ there is a finite $s_*\in(0,z]$,
a multiplier $\gamma\ge\ell_z/\ell_{s_*}$, a choice of
$\Pi_1^+$ as in Section~\ref{sec:mixed}, a polynomial $P_{\rm odd}$
as above, and constants satisfying
\begin{equation}\label{eq:allowed}
         A>0,\quad T\ge0,\quad A+T<4,\qquad
         0<\kappa<2A-\frac{A^2}{4+Q(z)}
\end{equation}
such that for all $b,c,e,r$,
\begin{equation}\label{eq:target}
 \gamma\av{\mathcal R_{s_*}(t)}+P_{\rm odd}
 \ \le\ \Pi_1^++\kappa b^2+A(c^2+e^2)+T|b|\mathcal B(b,c,e,r).
\end{equation}
\end{proposition}

At $0<z\le1/2$ the choices are explicit. In \eqref{eq:special}
and \eqref{eq:piplus} take the exact decimals
\begin{align}
 w_0&=.335,\quad\theta=1.095,\quad \nu=3.99,\quad
 K_0=k_0+2\theta=7.51665,\notag\\
 A&=3.999,\qquad\kappa=7.69,\quad T=0,\qquad
 s_*=z,\quad\gamma=1,\quad P_{\rm odd}=\frac{z^5}{24D(z)}P_5 .
 \label{eq:smallparams}
\end{align}
In this case write $\mathcal J=\Pi_0^+$ for the homogeneous
quartic part, and $P_4=\av{t^4}-\mathcal J$. More explicitly, putting
$Y=c^2+e^2$,
\begin{align}
 \mathcal J={}&[1-(\theta-w_0^2)^2]b^4+
    \lambda(c^4+e^4)+(6-6w_0^3+2\theta w_0)b^2Y\notag\\
   &+K_0 b^2r^2+4k_0 bcer+k_0 c^2e^2+\nu Yr^2,\label{eq:quartic}\\
 \Pi_a^+={}&\mathcal J-a^2(K_0 b^2+\nu Y).\notag
\end{align}
The subscript 0 in $\Pi_0^+$ sets the scale parameter in
\eqref{eq:piplus} to zero, independently of the notation for the
untilted residual. The inequality for $\kappa$ follows from
$Q(1/2)>48$ by the series for $D$.
For $z\ge1/2$ the intervals and parameters are given in
\ttt{price.tbl}. The two choices at $z=1/2$ are independent.

\begin{proposition}\label{prop:zero}
For the parameters \eqref{eq:smallparams}, with $P_4,P_5$ independent
of $z$, every nonzero real tuple $(b,c,e,r)$ satisfies
\begin{equation}\label{eq:cone}
               24\av{g(t)}>P_4(b,c,e,r)+P_5(b,c,e,r).
\end{equation}
\end{proposition}

Proposition~\ref{prop:zero} uses strictness at nonzero tuples.
For the limiting procedure at the origin the margin
$K_0-15/2=.01665$ will matter. The same scalar verification used
for $0<z\le1/2$ proves \eqref{eq:cone} in rescaled coordinates.
For the other intervals the radical term in \eqref{eq:target}
is paid from the actual sum $U$. The next section makes this
statement precise without exchanging any limit at an infinite
exponent.

\section{All positive limits of the scaled degree}\label{sec:positive}

Fix a subsequence in \eqref{eq:seq} with $pa\to z\in(0,\infty]$.
All constants here may depend on $z$. Use the matching at a
sufficiently small fixed cutoff $\eta_0$ and later at smaller fixed
$\eta$. Upon decreasing the cutoff, $H$ can only decrease and
$\cL,D_4,U$ do not change. In particular $H+\cL=O(d)$ with a
constant independent of all later choices. We have
$s=O_z(a\log(1/a))$ in \eqref{eq:cap}.

\subsection{The subdivision}
Put $\xi=1/12$, $S=\{h_i\le a^{1-\xi}\}$, $J$ the other matched
pairs, and $V$ the union of the endpoints of $J$ with $E$.
For each fixed $\eta$ the family $S$ eventually coincides with
that for $\eta_0$. We have
\begin{align}
 F_S&=O(d),&
 \sqrt{F_J}&\le (C\eta^{3/2}+o(1))\sqrt{H_J},&
 B_J&=o(H_J),\label{eq:positiveJ}\\
 |V|&=O_\eta(a^{-3+\xi}),&
 \fn{T_2(V)}&=O_\eta(a^{\xi/2}d).\notag
\end{align}
Indeed apply Proposition~\ref{prop:budget} at $\eta_0$ for $F_S$.
In \eqref{eq:dyad} the second coefficient times $\sqrt{H_J}$
is $O_z(a^{3\xi/4}\log^{7/4}(1/a))$. Also
$B_J\le a^2|J|\sqrt{F_J}$ and $|J|\le H_J/a^{1-\xi}$.
For $V$ the sum of squared Gram entries is at most
$2|V|+|V|^2/d+O_\eta(|V|\sqrt d)$, by separating the diagonal and
mates and applying Cauchy--Schwarz to $\sum' w$.
This verifies \eqref{eq:smallset}.

\subsection{If the small pairs carry very little error}
Suppose first that $H_S=o(d)$. Let $\cP$ be the sum of $P^+(t)$
in \eqref{eq:positivepair} on all ordered contacts between distinct
pairs of $S$. Then
\begin{equation}\label{eq:tiny}
             B_S=o(H_S),\qquad F_S=o(H_S+\cP).
\end{equation}
The first follows from $B_S\le a^2 H_S^2$. On $S^2$ the entries
$0<g_{ij}\le K a$ for fixed $K$ contribute $o(H_S/a)$ in cubes
and $o(aH_S)$ in fifth powers by $\sum g_{ij}^2\le H_S^2$.
Diagonals also satisfy these bounds by the cutoff in $S$. Above
$Ka$ off the diagonal take a contact $t\ge g_{ij}/4$. Uniformly
for $K$ large,
\[
       a g_{ij}^3+g_{ij}^5/a\le \eps_K P^+(t),\qquad\eps_K\to0 .
\]
This follows from $Z(t)\ge e^{c_z t/a}$ and $aL\le2$. Send $d$
to infinity first, then $K$ to infinity. Positivity of both complete
odd sums bounds the absolute sums by twice their positive parts.
Cauchy--Schwarz between the two powers proves \eqref{eq:tiny}.

Use \eqref{eq:positivepair} on every pair against every other
label, then a second time against $E$. The quadratic cost over
all $X$ is at most $A_0H+o(H+\cL)$ by \eqref{eq:secondrow},
\eqref{eq:positiveJ}, \eqref{eq:tiny} and
$\sqrt{B_*}\le\sqrt{B_S}+\sqrt{B_J}$. Against $E$ it costs $o(H)$
by the operator bound for $V$. By \eqref{eq:festi} the quartic
cost on both orientations together is at most
\[
            O_z(\eta)(H+\cL)+o(H+\cL+\cP),
\]
where $O_z(\eta)$ denotes a constant depending on $z$ times $\eta$.
Combining \eqref{eq:mate} and \eqref{eq:unmatched} in
\eqref{eq:tilted} yields
\begin{align*}
 e_p\ge{}&\cL+(4-A_0)H+(1-\gamma_\eta^2)m+\delta_0\cP\\
         &\quad-O_z(\eta)(H+\cL)-o(H+m+\cL+\cP).
\end{align*}
This contradicts \eqref{eq:seq} for sufficiently small fixed $\eta$.
We may therefore pass to a subsequence such that
\begin{equation}\label{eq:macros}
                   H_S\ge c_* d,\qquad c_*>0 .
\end{equation}
The same $c_*$ works for every later fixed $\eta$.

\subsection{Contacts outside the square of small pairs}
For all contacts between different pairs except those in $S^2$,
and for both orientations of the matched to uncovered contacts,
the total residual is at most
\begin{equation}\label{eq:outside}
                 A_0 H_J+O_z(\eta)d+o(d).
\end{equation}
For the forward orientation from $J$ against all other labels
use Lemma~\ref{lem:positivepair}, \eqref{eq:secondrow} and
\eqref{eq:positiveJ}. The same lemma against $E$ covers the
reverse orientation with an additional quadratic cost $o(d)$.
The fourth costs are $O_z(\eta)d+o(d)$ by \eqref{eq:festi}.

For the forward orientation from $S$ against $V$ and the reverse
against $E$, the quadratic cost is $o(d)$ by \eqref{eq:positiveJ}.
For $y\in E$ the sum of $(v_i\cdot y)^4$ over $i\in S$ and $y\in E$
is at most $C(1+s^2m)\sum_S h_i^2=o(d)$.
Indeed test the direction of $v_i$ in \eqref{eq:project} above
$2\sqrt s$ on both signs and bound the remaining projections
directly. For $j\in J$ both products of $v_i$ against the endpoints
of $j$ are at most $2s$ and sum to $g_{ij}$. Hence each with
magnitude above $4s$ is bounded in magnitude by $2|g_{ij}|$.
The resulting fourth sum is bounded by
\[
 C s^2 H_S\|T_2(V)\|_{\op}
              + C\sum_{i\in S,\,j\in J} g_{ij}^4
       \le o(d)+ C\sqrt{F_S F_J}
       \le o(d)+O_z(\eta^{3/2})d .
\]
This proves \eqref{eq:outside}. In this estimate and below the
leading constants may depend on $\eta_0$ and $z$, while the
little-oh terms may depend on the later fixed $\eta$.

\subsection{Positive kernels and errors on the diagonal}
In the rest of this section divide all four variables of
\eqref{eq:square} by $a$, denoting the results again by $b,c,e,r$.
Thus $t=b+\sigma c+\tau e+\sigma\tau r$ gives the \emph{scaled}
contacts and $at$ the original ones. By positive kernels,
\begin{equation}\label{eq:oddpay}
                 a^4\sum_{i\ne j\in S}P_{\rm odd}\ge-o(d).
\end{equation}
Here and below $i\ne j\in S$ means both indices in $S$. We detail
the verification since the diagonal of a high power need not be
small without a cutoff.

Pure powers $b^j$ are Gram matrices. For $b^j(r^2-1)$ at
$j=1,3,5$, first replace 1 by $\|u_i\|^2\|u_j\|^2$. This gives
the entrywise product of two positive semidefinite matrices, using
traceless squares of $u_i$. After multiplication by $a^4$ the error
for $j=1$ is at most
\[
 C a^3\sum_{S^2}|g_{ij}|(h_i+h_j)
       \lesssim a^3 H\sqrt{n\sum_S h_i^2}
       =O(a^{(1-\xi)/2}d).
\]
The factor for the higher powers is at most
$O(a^{-(j-1)\xi})$ since $|b|\le a^{-\xi}$. All errors are $o(d)$
as $\xi<1/9$. The diagonal costs at most
$C a^{2-j}\sum_S h_i^j=O(a^{1-(j-1)\xi}H)$ with $r^2$, or
$O(a^{3-(j-1)\xi}H)$ for pure powers, including degree nine.

For $b(r^2-1)+2cer$, take three times the Gram matrix of the
traceless parts of $\sym(p_i\otimes u_i\otimes u_i)$, divided
by $a^3$. As $p_i\perp u_i$, the subtracted term is
$b\|u_i\|^2\|u_j\|^2/(a^2(d+2))$. The extra factor
$d/(d+2)$ costs $O(a^5 nH)=o(d)$ beyond the preceding replacement.
For the mixed fifth powers, let $W_A(i)$ have two copies of $u_i$
in the slots $A\subset\{1,\ldots,5\}$ and three copies of $p_i$
elsewhere. Ten times the Gram of the average of these ten tensors,
divided by $a^5$, gives $b^3r^2+6b^2cer+3bc^2e^2$. Instead form
$\sum_{A\ni l} W_A(i)$ for each slot $l$ and sum the five Gram
matrices. Division by $20a^5$ gives $b^3r^2+3b^2cer$, since equal
subsets are counted twice, intersections of size one once, and
disjoint subsets never. The diagonal costs $O(a^{-1}\sum_S h_i^3)$
after multiplication by $a^4$. This proves \eqref{eq:oddpay}.

\subsection{Passing from a finite anchor to the actual degree}
Take the parameters of Proposition~\ref{prop:scalar} and put
\[
 p_*=\min(p,\lfloor s_*/a\rfloor),\qquad
 \lambda_d=\min\{1,L_p/(\gamma L_{p_*})\}.
\]
Then $ap_*\to s_*$ and $\lambda_d\to
\ell_z/(\gamma\ell_{s_*})\in(0,1]$. If the ratio exceeds one, the
excess tends to zero. By Lemma~\ref{lem:ordering}, on each fixed
box in $(b,c,e,r)$,
\begin{equation}\label{eq:anchor}
  a^{-4}\av{R_p(at)}
   \le \lambda_d\gamma\av{\mathcal R_{s_*}(t)}
       +o(1)\big[b^2+c^2+e^2+(r^2-1)^2\big].
\end{equation}
Indeed apply monotonicity with the exact ratio first, and then
\eqref{eq:conv} at the finite anchor. The error being differentiated
is the difference between the averaged finite anchor times
$L_p/L_{p_*}$ and the averaged limiting anchor times
$\lambda_d\gamma$. It vanishes together with its first derivatives at
$(b,c,e,r)=(0,0,0,\pm1)$ by the exact node identities. All second
derivatives of the error tend uniformly to zero on compact sets.
Taylor expansion at these points gives the stated estimate, also
covering the truncation of the ratio.

The sum on $i\ne j\in S$ of the bracket in \eqref{eq:anchor},
multiplied by $a^4$, is $O_\eta(d)$. For the first three variables
use \eqref{eq:secondrow} or \eqref{eq:U}. For the last one, Jensen
bounds $(S_2-1)^2$ by $\av{w(at)}/a^4$, and
$(r^2-1)^2\lesssim(S_2-1)^2+b^2+c^2+e^2$ by separating
$S_2\le2$ and $S_2>2$. Use \eqref{eq:budget}.

To control the radical, put $U_p(t)=w(at)Z_p(at)/a^4$ in scaled
coordinates. On any fixed box, by \eqref{eq:geomz},
\[
 \av{Z_p(at)^{-1}}\le(1+O_{\rm box}(a))
              \left(1+\frac{\sqrt{S_2}-b}{2}\right).
\]
Indeed $Z_p(at)^{-1}\le1$ for $t\ge0$ and is at most
$(1-t)/(1+at)$ for $t<0$. Apply Cauchy--Schwarz to $1-t^2$
with factors $\sqrt{Z_p(at)}$ and its reciprocal. This gives
\begin{equation}\label{eq:radpay}
 \mathcal B\le(1+O_{\rm box}(a))\sqrt{2\av{U_p(t)}} ,\qquad
 4a^4\sum_{i\ne j\in S}|b|\sqrt{2\av{U_p(t)}}\le
       \sqrt{B_S U/2}\le (1+o(1))H_S .
\end{equation}
The last step uses \eqref{eq:U} and $B_S\le H_S^2/d$.
This avoids taking a limit of $U_p$ at $z=\infty$.

There is no need to integrate a limiting exponential outside compact
boxes. Replace the right side of \eqref{eq:anchor} there by the
desired upper bound obtained by substituting \eqref{eq:target}
and \eqref{eq:radpay}. The positive part of the error is bounded
by $C(1+M_0)^7$, where $M_0=\max(|b|,|c|,|e|,|r|)$, by
\eqref{eq:polytail} and the degrees of the polynomials.
In fact
\[
                a^4\sum_{\substack{i\ne j\in S\\M_0>8}} M_0^9=O_\eta(d).
\]
To see this, use that $M_0$ is at most the largest absolute
contact, in turn at most $4|b|+3t_{\max,+}$, where $t_{\max,+}$
is the largest positive part of the four scaled contacts. On
$t_{\max,+}>2$ any fixed power is bounded by the corresponding
$U_p$ times a constant, by the exponential estimate in
\eqref{eq:polytail}. The positive part of $b$ is at most
$t_{\max,+}$, and for $|b|\le2$ the quadratic bound suffices.
For the negative part of $b$ use positivity of the ninth Gram
power with the diagonal bound above. If $M_0>8$ and $t_{\max,+}\le2$,
then $4|b|+6>8$, so $|b|>1/2$ and $M_0\le16|b|$.
This proves the stated bound on the tail. The error on $M_0>K>8$ is $O_\eta(d/K^2)$ in summed units. Taking the
dimension to infinity before increasing $K$ proves a total
error of $o(d)$.

\subsection{Completion of the comparison}
Multiply \eqref{eq:target} by $\lambda_d$ and apply the preceding
bounds. The homogeneity of the terms with their scale parameter
in \eqref{eq:pi}--\eqref{eq:piplus} gives
$a^4\Pi_1^+(b,c,e,r)=\Pi_a^+(ab,ac,ae,ar)$.
Using \eqref{eq:oddpay}, \eqref{eq:mixed} and \eqref{eq:quad} yields
\begin{equation}\label{eq:positivesum}
 \begin{split}
 4\sum_{i\ne j\in S}\av{R_p(at)}\le{}&
 \lambda_d\left[\cH_4+(A+T)H_S+A\sqrt{B_S}\,a\sqrt{D_2}
                 +\frac{\kappa-2A}{4}B_S\right]+o(d).
 \end{split}
\end{equation}
All remaining terms in $\cL$ after reserving $\cH_4$ dominate
$(4+Q(z)-o(1))a^2D_2$ by \eqref{eq:coef}. Complete the square
against the mixed term in \eqref{eq:positivesum}. The resulting
coefficient of $B_S$ is at most
\[
         \frac{\lambda_d}{4}\left(\kappa-2A+
                \frac{\lambda_d A^2}{4+Q(z)-o(1)}\right)<0
\]
by \eqref{eq:allowed}. Combining \eqref{eq:tilted},
\eqref{eq:unmatched}, \eqref{eq:mate}, \eqref{eq:outside} and
\eqref{eq:positivesum} now gives
\[
 e_p\ge(4-A-T)H_S+(4-A_0)H_J+
         (1-\gamma_\eta^2)m-O_z(\eta)d-o(d).
\]
Fix $\eta$ small enough using \eqref{eq:macros}, then take $d$
large. The right side is bounded below by a positive multiple of
$d$, contradicting \eqref{eq:seq}. This finishes all positive
limits, including infinity.

\section{Degrees small compared with the square root of the dimension}
\label{sec:soft}

Assume $pa\to0$ in \eqref{eq:seq}. Then $k=p$ and
$T_2(X)\preceq(1+o(1))d I$. Here $\cL+H+m$ can be arbitrarily
small, so absolute $o(d)$ errors in the last comparison would
not suffice. We use the scaling of \eqref{eq:gsmall}. In the
next two lemmas take arbitrary real $B,C,E',R'$ and write
\[
 X'=B+\sigma C+\tau E'+\sigma\tau R',\qquad
 Y=C^2+(E')^2,\qquad V_0^2=B^2+Y,\qquad \beta=pa .
\]
The condition on the arguments is $|X'|\le p$ for all four signs.
We use $E'$ and $R'$ here to avoid confusion with the uncovered
set and the residual.

\begin{lemma}\label{lem:softtransfer}
There exists an absolute $\epsilon_0>0$ such that eventually
\begin{equation}\label{eq:softtransfer}
 \av{\Pow_p(X')}+P_5(B,C,E',R')
   \le (1-\epsilon_0)\mathcal J(B,C,E',R')+.001\beta^2 V_0^2
\end{equation}
throughout the indicated domain, with the parameters of
\eqref{eq:smallparams}.
\end{lemma}
\begin{proof}
In this proof we suppress the primes on the four coordinates and
their sign sum. First,
\begin{equation}\label{eq:coercive}
 \mathcal J\gtrsim V_0^4+R^2V_0^2 .
\end{equation}
Indeed in \eqref{eq:quartic}, writing $k_2=6-6w_0^3+2\theta w_0$,
the possibly negative term has magnitude at most
$12\lambda|BR|Y$. Use $\lambda(C^4+E^4)\ge\lambda Y^2/2$
and
$2\sqrt{\nu k_2}+2\sqrt{(K_0/2)(\lambda/4)}>12\lambda$.
A fixed positive fraction of each square can be reserved. Also
$1-(\theta-w_0^2)^2>0$.

If no uniform margin exists, take failures with
$\epsilon_0\downarrow0$. A nonzero finite limiting tuple is ruled out
by \eqref{eq:glimit} and Proposition~\ref{prop:zero}. For unbounded
tuples divide the coordinates by their maximum magnitude and pass
to a limit. A positive limiting contact gives an exponential
saving by \eqref{eq:polytail}. Otherwise the limiting mean is
negative. Normalize further to $B=-1$ and reverse one sign if
needed so that $R\ge0$. Since all limiting contacts are nonpositive,
$0\le R\le1$, $|C+E|\le1-R$, and
\[
  P_5\le -1/5+\tfrac25\cdot\tfrac32 R(1-R)^2
       \le-1/5+\tfrac25\cdot\tfrac29<0.
\]
This negative fifth power dominates the fourth-power upper bound.

It remains to consider tuples tending to zero. By expanding the
odd polynomial in \eqref{eq:gsmall}, its average plus $P_5$ is
\begin{equation}\label{eq:oddzero}
 -5 l_p B R^2(R^2-\beta^2)+o(V_0^4+R^2 V_0^2)+o(\beta^2 V_0^2).
\end{equation}
Indeed the only terms linear in $B,C,E$ are the displayed ones,
and every remaining term is of degree five, or degree three times
$\beta^2$, with at least two factors among $B,C,E$. If
$|R|=O(V_0)$ the leading term also lies in the errors, so
\eqref{eq:coercive} suffices. This includes the zero tuple, where
both sides vanish. Otherwise take a subsequence with $V_0=o(|R|)$.
Then
\[
 \mathcal J\ge K_0 B^2 R^2+c(V_0^4+YR^2)
\]
for some absolute $c>0$, by absorbing $4k_0 BCER$ in $\nu YR^2$.
Test $X(X^2-\beta^2)$ against $\sigma\tau$ to get
\begin{align*}
 \av{X^2(X^2-\beta^2)^2}
 &\ge\big(R(R^2-\beta^2)+3RV_0^2+6BCE\big)^2\\
 &\ge(1-\delta) R^2(R^2-\beta^2)^2-o(V_0^4+R^2 V_0^2)
\end{align*}
for any fixed $\delta>0$. By \eqref{eq:gsmall} the negative
remainder supplies at least $1/30-o(1)$ times this average in
absolute value. Completing the square against the leading term of
\eqref{eq:oddzero} costs at most
$(7.5/(1-\delta)+o(1))B^2R^2$, since $5l_p\to1$.
For sufficiently small $\delta$ this is strictly below $K_0 B^2R^2$
in coefficient. This proves \eqref{eq:softtransfer}, including
tuples approaching the moving double nodes.
\end{proof}

For larger defects we need a different estimate which does not
contain a term $C^2R'^2$ or $(E')^2 R'^2$ by itself.
\begin{lemma}\label{lem:trans}
There exist absolute $C_1,K_1>0$ such that eventually
\begin{equation}\label{eq:trans}
 \av{\Pow_p(X')+\half\one_{X'>K_1}\big((X')^2-\beta^2\big)^2 Z(X'/p)}
 \le C_1 \mathcal A+o(1)\beta^2 V_0^2 ,
\end{equation}
uniformly on the indicated domain, where
$\mathcal A=B^4+B^2(Y+(R')^2)+C^2(E')^2$.
\end{lemma}
\begin{proof}
Again suppress primes. Near zero put $D'=C^2+E^2+R^2$ and
$Q'=X(X^2-\beta^2)$. Direct expansion gives
\begin{align*}
 \av{X^5-5\beta^2 X^3/3}
   ={}&5B\av{(X-B)Q'}+B^5-5B^3D'-5\beta^2 B^3/3\\
     &+(20D'-30B^2-10\beta^2)CER.
\end{align*}
In a fixed sufficiently small box $W_p(X)\ge c_0 X^2$.
By Cauchy--Schwarz the first term after multiplication by $l_p$
is absorbed by $C B^2D'$ and half of $c_0\av{(Q')^2}$.
The terms in $B^5,B^3D',B^2CER$ are $O(\mathcal A)$ there.
The terms with $\beta^2$ are $o(\beta^2)V_0^2$ along any sequence
tending to zero. When $\sqrt{D'}\le2\beta$ we have
$D'|CER|=O(\beta^3 Y)$. Otherwise one contact has magnitude
at least $\sqrt{D'}>2\beta$, so $\av{(Q')^2}\gtrsim(D')^3$.
Use $D'|CER|\le(D')^{3/2}|CE|$ and the remaining half of the
square. These estimates give an absolute coefficient on
$\mathcal A$ near zero.

On each compact annulus where $\mathcal A=0$ the contacts come
in opposite pairs, since $B=0$ and $CE=0$. Their mean limit in
\eqref{eq:glimit} is strictly negative by the even exponential
series starting in degree six. At infinity normalize by the largest
absolute coordinate. If $\mathcal A$ vanishes in the limiting
direction, some normalized contact is positive. Even half the
exponential then dominates the quartic upper bound. On all other
limiting directions $\mathcal A$ controls that bound. For precision,
on the compact set of normalized directions a neighborhood of the
zero set of $\mathcal A$ has a positive contact bounded below
uniformly. On its complement $\mathcal A$ is bounded away from
zero. Thus one first fixes a large outer radius with the half
saving, then chooses $K_1$ above every contact within that radius.
On the bounded region away from the origin, compactness and the
strict sign on the zero set give a fixed coefficient on
$\mathcal A$. At the origin the errors with $\beta^2$ have
coefficients tending to zero with the radius. To see uniformity
with a single coefficient, the limiting proof near zero with
$\beta=0$ already bounds the ratio by the absolute coefficient
just obtained. Increase that coefficient by one. Any failures with
a fixed positive tolerance multiplying $\beta^2 V_0^2$ must then
approach the origin, where the expansion above excludes them.
\end{proof}

\subsection{The small pairs}
Return to the unscaled coordinates of \eqref{eq:square}.
Choose a small constant $\delta>0$ and set
\[
       \theta_p=\delta p^{-1/2},\qquad S=\{h_i\le\theta_p\},
       \qquad J=\{h_i>\theta_p\}.
\]
Write $V$ for the endpoints of $J$ together with $E$. Then
$|V|=O_{\eta,\delta}(d\sqrt p)$ by \eqref{eq:budget}.
The projection estimate \eqref{eq:project} and its no-cutoff version
give $\|T_2(V)\|_{\op}\le2(1+s|V|)=o(d)$, proving
\eqref{eq:smallset}.

Apply Lemma~\ref{lem:softtransfer} at $p(b,c,e,r)$ and divide by
$p^4$. On summing, the term $pP_5$ costs at most
$C p\sum_S h_i^3\le C\delta^2 H$ upon omitting the diagonal
by the fifth-power Gram representations of Section~\ref{sec:positive},
now with unscaled variables. For the quartic term use
\eqref{eq:quartic} and Proposition~\ref{prop:mixed}.
The remaining quadratic cost per average is bounded by
\[
         3.995\, a^2(2b^2+c^2+e^2)
\]
since $K_0<2\nu$, $\nu=3.99$ and $\epsilon_0$ may be taken in
$(0,1)$. The total including all four contacts is at most
$4(3.995)a^2\ip{\Gamma}{T_2(X)}\le(3.995+o(1))H_S$.
We obtain
\begin{equation}\label{eq:sssoft}
 4\sum_{i\ne j\in S}\av{R(t)}\le
 (1-\epsilon_0)\cH_4+3.995H_S+C\delta^2 H+o(H+\cL).
\end{equation}

\subsection{A retained contribution on the other pairs}
Let $\cP$ be the sum of $w(t)Z(t)$ over ordered contacts with
$t>K_1/p$ between distinct pairs in $J$ alone. Set
\[
               M_0=H+\cP,\qquad N=H+\cL+m+\cP .
\]
We claim
\begin{equation}\label{eq:jsoft}
 \sqrt{F_J}\le C\eta^{3/2}\sqrt H+o(\sqrt{M_0}),\qquad
 \fn{\cJ_J}^2\le C\eta H+o(M_0),
\end{equation}
where the matrix operator $\cJ_J$ is defined in the proof of
Lemma~\ref{lem:smallgroup}. For $h_i>p^{-1/4}$ use
\eqref{eq:dyad} since $s^{7/2}p^{3/8}H=o(1)$. For the remaining
single interval $I'=\{\theta_p<h_i\le p^{-1/4}\}$,
$|I'|\le\sqrt p H/\delta$. At fixed $K'>4K_1$ the off-diagonal
positive entries $g\le K'/p$ therefore satisfy
\[
       \sum (g^3/p+p g^5)\lesssim_{K',\delta} H^2/p^3=o(H).
\]
Above this range take $t\ge g/4$ and use
$g^3/p+p g^5\le\eps_{K'}w(t)Z(t)$ with $\eps_{K'}\to0$ by
the exponential bound. Let $p$ tend to infinity before $K'$.
The diagonal costs at most $p^{-1/2}H$ in cubes and $H/p$ in
fifth powers. By the complete odd sums,
\[
 \sum_{(I')^2}|g|^3=o(p M_0),\qquad
 \sum_{(I')^2}|g|^5=O(M_0/p).
\]
Thus $F_{I'}=o(M_0)$ by Cauchy--Schwarz, and the first estimate
in \eqref{eq:jsoft} follows by the triangle inequality.
For any distinct pair indices in $J$ the absolute values of the
four contacts are at most $|g|+3 t_{\max,+}$ with the positive
maximum taken on that square. The fourth sum of these maxima
is $o(M_0)$ by the same split at $K'/p$, now using
$|J|\le\sqrt p H/\delta$. Each $\ip{J_i}{J_j}$ is a signed
sum of four squared products. The diagonal in $\fn{\cJ_J}^2$
costs at most $4\eta H$, which proves the second estimate.

Use Lemma~\ref{lem:trans} for all ordered squares touching $J$,
retaining the half contribution just on $J$ against $J$. To
bound the quartic terms, take $i\in J$ and $j$ from the full
matching, and include the transpose at the end. By
\eqref{eq:festi} and \eqref{eq:jsoft} the sums of $b^4,e^4$
are $O(\eta)(H+\cL)+o(N)$, since both use $p_i=v_i/2$.
The sum of $c^4$ is $O(H+\cL)$. The terms
$b^2c^2,b^2e^2,c^2e^2$ are thus bounded in sum by
$O(\sqrt\eta)(H+\cL)+o(N)$. For the remaining term use
\[
 \sum_{i\in J,\,j\in *}(br+ce)^2
       =\tfrac1{64}\ip{\cJ_J}{\cJ_*}
       \le O(\sqrt\eta)(H+\cL)+o(N)
\]
by \eqref{eq:jesti}, since $\ip{J_i}{J_j}=8(br+ce)$.
This bounds the sum of $b^2r^2$ as well. The quadratic errors in
\eqref{eq:trans} after rescaling cost $o(H)$ by \eqref{eq:U}.
In total these squares contribute at most
\begin{equation}\label{eq:outsidesoft}
      -\cP/2+O(\sqrt\eta)(H+\cL)+o(N)
\end{equation}
to the ordered sum of residuals.

\subsection{The uncovered labels}
For the Gram matrix $((x\cdot y)^2)_{x,y\in E}$ retain just its
diagonal and those entries with $x\cdot y<-2\sqrt s$. This symmetric
nonnegative matrix has bounded row sums by \eqref{eq:project}.
The remainder has squared Frobenius norm $o(m)$ by the shallow
fourth estimate in Section~\ref{sec:budget}. Passing to the
corresponding frame operator as before gives
$\fn{(T_4(E)-CI)_+}=o(\sqrt m)$.
Test this bound against the positive operator
$\sum_{i\in *}v_i^{\otimes4}$, with trace at most $\eta H$ and
squared norm $O(H+\cL)$ by \eqref{eq:festi}. Thus
\begin{equation}\label{eq:e4}
          \sum_{i\in *,\,y\in E}(v_i\cdot y)^4
                         \le C\eta H+o(N).
\end{equation}
Use the last assertion of Lemma~\ref{lem:uniformpair} on each pair
against each uncovered label and double for the reverse orientation.
The quadratic cost is $O(p^{-2}(1+sm)H)=o(H)$, by the projection
bound without cutoff and $d\log p=o(p^3)$. The quartic cost is
covered by \eqref{eq:e4}.

Within $E$ use \eqref{eq:unmatched} and on mates use \eqref{eq:mate}.
Combining with \eqref{eq:sssoft} and \eqref{eq:outsidesoft} gives
\begin{align*}
 e_p\ge{}&(\epsilon_0-O(\sqrt\eta))\cL+
      (.005-C\delta^2-O(\sqrt\eta))H\\
        &+(1-\gamma_\eta^2)m+\cP/2-o(N).
\end{align*}
Here $\cL\ge\cH_4$. All displayed leading constants are independent
of the small fixed cutoffs. Choose $\delta$ and $\eta$ small, then
take $d$ large. This contradicts \eqref{eq:seq} even for $N$ tending
to zero. Together with Section~\ref{sec:positive} it proves
Theorem~\ref{th:single}, subject only to the scalar results proved
in the appendices.

\section{Positive mixtures and quantitative stability}
\label{sec:aggregate}

For $f=\sum_{j\ge0}b_j f_j$ as in the introduction let
\[
       \omega_f=W_f^{-1}\sum_{j\ge6}
               b_j\divi_j\min(1,j^2/d)
\]
when $W_f>0$. By \eqref{eq:law},
$\divi_j\le(1+a)^j\binom{j-1}4$. Since the series for $f$ converges
at an argument larger than $a$, $W_f$ is finite.

\begin{theorem}\label{th:mixtures}
Let $J_d=C\ThetaD$ with $C$ as in Theorem~\ref{th:single}.
For all sufficiently large $d$, if $W_f>0$ and
\begin{equation}\label{eq:tail}
              \sum_{6\le j<J_d} b_j\divi_j\le\epsilon W_f
\end{equation}
for an absolute sufficiently small $\epsilon>0$, then
\begin{align}
 \Delta_f\ge c\min\bigg\{d,\ M+
       \frac1{W_f}\sum_{j\ge6} b_j\divi_j
            \left(\cL_j+\sum_{\off}\Psi_j(t)\right)\bigg\}.
 \label{eq:strong}
\end{align}
Here $\cL_j$ refers to the tilted comparison at degree $j$.
Equality in \eqref{eq:benchmark} holds precisely for signed complete
systems. In particular
\begin{equation}\label{eq:geometry}
          \Delta_f\ge c'\min\Big\{d,M+\omega_f\sum_{\off}\Psi(t)\Big\}.
\end{equation}
The same results hold if the weights $\divi_j$ in the \emph{test}
\eqref{eq:tail} are replaced on both sides by $j^4$ for $j\ge6$.
\end{theorem}

\begin{proof}
Degrees through five have nonnegative excess by the moment
identities. Apply Theorem~\ref{th:single} to $j\ge J_d$ and
the second inequality in \eqref{eq:retained} below the threshold.
Choosing $\epsilon$ small gives $\Delta_f\ge c_1 B_X$.
This already suffices if $M\ge d$. Otherwise take a convex
combination with a sufficiently small fixed fraction of the first
inequality of \eqref{eq:retained}, summed with the normalized
weights $b_j\divi_j/W_f$. The term $C M$ is absorbed by half the
first bound. This gives \eqref{eq:strong}. If a series is infinite
at 1, truncate first and use the finite benchmark and nonnegativity
of the retained sums in passing to the limit. Equivalently all
negative parts of the unnormalized excess series are bounded by
the convergent benchmark series. If $M=0$, the equality argument
of Section~\ref{sec:comparison} applies, since some degree at
least six has positive weight.

The proof of Lemma~\ref{lem:uniformpair} and monotonicity of the
convex remainder at positive $t$ imply
$\Psi_j(t)\gtrsim(1+t)w(t)\min(1,L_j^2t^2)$ uniformly.
By \eqref{eq:L}, $L_j\gtrsim\min(j,\sqrt d)$, proving
\eqref{eq:geometry}. Finally $\divi_j/j^4$ is nondecreasing for
$j\ge6$ by \eqref{eq:weight}, since for $l\ge4$ the quantity
$\binom{j-1}{l}/j^4$ on its support is
$j^{l-4}\prod_{i=1}^l(1-i/j)/l!$. Weighting by $\divi_j$
therefore decreases the lower-tail probability relative to
weighting by $j^4$.
\end{proof}

\begin{proof}[Deduction of Theorems~\ref{th:main} and \ref{th:quant}]
Set
\[
 m_f^4=\frac{\sum_{j\ge0}j^4 b_j}{\sum_{j\ge0}b_j}
      =\frac{f^{(4)}(0)+6f^{(3)}(0)+7f''(0)+f'(0)}{f(0)}.
\]
Jensen's inequality gives $m_f\ge f'(0)/f(0)$. If
$m_f\ge\epsilon^{-1/4}J_d$, then $W_f>0$ for large $d$ and
\[
 \frac{\sum_{6\le j<J_d} b_j\divi_j}{W_f}
 \le \frac{\sum_{0\le j<J_d}j^4 b_j}{\sum_{j\ge0}j^4 b_j}
 \le (J_d/m_f)^4 .
\]
Here the monotone ratio argument still holds on setting the
low-degree weights to zero on the left. Similarly
$\omega_f\ge(15/16)\min(1,m_f^2/(4d))$ by taking the cutoff
$m_f/2$. Thus Theorem~\ref{th:mixtures} gives the claimed
comparisons, increasing the constant in \eqref{eq:slope}.
If $\Delta_f\le c'\omega/d^2$, the minimizing matching is perfect
because its number of uncovered labels is below one. Moreover
$D_4+H+\sum_{\off}\Psi(t)\lesssim\Delta_f/\omega$.
Apply Theorem~\ref{th:round} below, decreasing $c'$ as necessary.
\end{proof}

\section{Exact reconstruction}\label{sec:rounding}

The following result uses no bound on the largest inner product
and no potential. Its scale refers to a sum over all labels.

\begin{theorem}\label{th:round}
Let $d\ge16$. Suppose the $n$ labels have a perfect matching and
put
\[
               \varepsilon=D_4+H+\sum_{\off}\Psi(t).
\]
For absolute $c,C>0$, if $\varepsilon\le c/d^2$, there exists a
signed complete system $(y_i)_{i=1}^n$ satisfying
$\sum_i\|x_i-y_i\|^2\le C\varepsilon$.
\end{theorem}

\begin{proof}
All choices of the small absolute constant $c$ below can be made
simultaneously.

\smallskip\noindent\emph{From pairs to a projection.}
Write each pair as
$b_i\pm\sqrt{1-\|b_i\|^2}z_i$ with $z_i$ unit and $z_i\perp b_i$.
Then $4\sum\|b_i\|^2=H$. Replacing the pairs by $\pm z_i$ costs
$O(H)$ in total squared movement and $O(H)$ in the norm of the
change in the fourth tensor, since all odd terms in $b_i$ cancel.
Thus
\[
 \left\|\sum_i z_i^{\otimes4}-\frac n2\E z^{\otimes4}
                   \right\|_{\mathrm F}=O(\sqrt\varepsilon).
\]
Let $A$ be the Gram matrix of the traceless squares
$z_i^\circ=z_i z_i^\top-I/d$. Their frame operator on traceless
symmetric matrices differs from the identity by $O(\sqrt\varepsilon)$
in Frobenius norm, by compression of the preceding tensor equation.
Consequently
\begin{equation}\label{eq:approxproj}
      \|A\|_{\op}\le1+O(\sqrt\varepsilon),\qquad
      \fn{A^2-A}=O(\sqrt\varepsilon).
\end{equation}

Choose the plus endpoint of each pair as a representative.
The matrix of columns given by its traceless squares differs from
that for the $z_i$ by $O(\sqrt H)$ in Frobenius norm. By the
operator bound the same estimate holds for the difference of the
two Gram matrices. Every product $t$ between distinct representatives
is at least $-1/2$. Otherwise the product with the other endpoint
of the second pair would be at least $1/2-O(\sqrt H)$, forcing an
absolute positive contribution to $\Psi$ since $a\le1/4$.
For $t\ge-1/2$,
\[
                  \min\{(t^2-a^2)^2,t^4\}\le C\Psi(t).
\]
Indeed for $|t|\ge a/2$ use the first option, and otherwise
$\Psi(t)\gtrsim a^2 t^2$. Rounding the representative Gram first
and then choosing nearest entries in $A$ shows that there is a
symmetric zero-one matrix $B$ with ones on the diagonal such that
\[
         A_0=I-B/d,\qquad \fn{A-A_0}\le C\sqrt\varepsilon.
\]
In particular we choose $B_{ij}=1$ for off-diagonal products with
$(z_i\cdot z_j)^2\le a^2/2$.

\smallskip\noindent\emph{From a projection to classes.}
By \eqref{eq:approxproj},
\[
              \fn{B^2-dB}\le C d^2\sqrt\varepsilon<d/10.
\]
Each row has weight in $[.9d,1.1d]$. Rows related by an entry one
overlap in at least $.9d$ positions, while unrelated rows overlap
in at most $.1d$. Two rows related to a common row overlap in at
least $(.9+.9-1.1)d=.7d$ positions. This proves transitivity.
Each resulting class of size $r$ contributes $r|r-d|$ in Frobenius
norm on its block. Since $r\ge.9d$, integrality forces $r=d$.
There are $d/2+1$ classes.

Let $Z_*$ denote the matrix with columns $z_i$ in class order.
Form a candidate Gram matrix $C_*$ with identity diagonal blocks
and entries $\pm a$ on the other blocks, according to the signs of
$z_i\cdot z_j$. Then
\begin{equation}\label{eq:gramclose}
                   \fn{Z_*^\top Z_*-C_*}^2=O(d\varepsilon).
\end{equation}
Across classes use $(|t|-a)^2\le d(t^2-a^2)^2$ for the products
of the $z_i$ and the bound on $A-A_0$. Within each class one
must avoid losing a square root at zero. The ordinary Gram matrix
of the representatives differs from $Z_*^\top Z_*$ by
$O(\sqrt{dH})$ in Frobenius norm. Indeed $\|Z_*\|_{\op}=O(\sqrt d)$
by contracting the fourth tensor once with norm loss at most
$\sqrt d$, and the representatives have total squared movement
$O(H)$. Each off-diagonal representative product within a class
has magnitude below $.8a$, being within $O(\sqrt H)$ of one of
magnitude at most $a/\sqrt2$. For this range $t^2\le C d\Psi(t)$,
which proves \eqref{eq:gramclose}.

\smallskip\noindent\emph{Integer rigidity of the signs.}
For distinct classes $i,j$ write the cross-block of $C_*$ as
$C_{ij}=S_{ij}/\sqrt d$, with $S_{ij}$ a square sign matrix.
By \eqref{eq:gramclose}, each block of $d$ columns of $Z_*$ differs
from an orthogonal matrix by $O(\sqrt{d\varepsilon})$ in Frobenius
norm, by taking singular values. The operator norms are at most
two. Comparing the cross-blocks with the corresponding products
of orthogonal matrices gives, for distinct indices,
\begin{equation}\label{eq:signapprox}
 \fn{S_{ij}S_{ij}^{\top}-dI},\quad
 \fn{S_{ij}S_{jk}-\sqrt d\,S_{ik}}\ \le\
               C d\sqrt{d\varepsilon}\le\delta\sqrt d
\end{equation}
for arbitrarily small fixed $\delta$ by decreasing $c$.

First let $S$ be a sign matrix and
$L=SS^\top-dI,\ R=S^\top S-dI$. Their Frobenius norms agree.
If their common norm is below $\sqrt{d/2}$, the smallest squared
singular value of $S$ is at least $d/2$. Let $r,s$ be the numbers
of nonzero rows of $L,R$ respectively. For a nonzero row $w$ of
$L$, $wS$ is supported on at most $s$ coordinates by $LS=SR$
and symmetry of $R$. Each coordinate has magnitude at most
$\sqrt{|\operatorname{supp} w|}\|w\|$. Hence
$d/2\le s|\operatorname{supp} w|$. By integrality, summing gives
$rd/2\le s\fn{L}^2$. Transposition gives $sd/2\le r\fn{R}^2$.
Thus both defects vanish. This argument is a support uncertainty
estimate of the type used in \cite{EB}. All the $S_{ij}$ are
therefore Hadamard matrices.

Next, if $d$ were nonsquare, every entry of the second defect in
\eqref{eq:signapprox} would have absolute value at least
$\operatorname{dist}(\sqrt d,\mathbb Z)\ge1/(3\sqrt d)$, which is
impossible. Thus $J=S_{ij}S_{jk}-\sqrt d\,S_{ik}$ is integral.
With $S=S_{ik}$, orthogonality gives
\[
             \sqrt d(JS^\top+SJ^\top)+JJ^\top=0 .
\]
If $J$ has $r$ nonzero rows, then for any one of them, $w$,
the vector $wS^\top$ is supported on at most $r$ coordinates,
as is seen by taking the columns corresponding to zero rows
of $J$ in the identity. Its squared norm is $d\|w\|^2$.
Thus $r|\operatorname{supp} w|\ge d$ and either $J=0$ or
$\fn{J}^2\ge d$. The latter is excluded by \eqref{eq:signapprox}.

\smallskip\noindent\emph{Alignment.}
We have proved $C_{ij}C_{jk}=C_{ik}$, including repeated indices
with $C_{ii}=I$. Thus $C_*=Y_*^\top Y_*$, with consecutive blocks
of $Y_*$ equal to $C_{1i}$. These are exactly the bases sought.
Write $l=d/2+1$, $U=(Z_*Z_*^\top)^{-1/2}Z_*$, $V=Y_*/\sqrt l$.
Both have orthonormal rows. To record the dependence on $d$, put
$E_0=\fn{Z_*^\top Z_*-C_*}$. The singular values $s_i$ of $Z_*$
satisfy $\sum_i(s_i^2-l)^2\le E_0^2$, by expanding the squared
norm and using $C_*\preceq l I$. The rank is $d$ by
\eqref{eq:gramclose}. It follows that
\[
    \fn{Z_*-\sqrt l\,U}\le E_0/\sqrt l,\qquad
    \fn{U^\top U-V^\top V}\le 2 E_0/l .
\]
By singular value decomposition of $UV^\top$ there is an orthogonal
$O$ with $\fn{U-OV}^2\le\fn{U^\top U-V^\top V}^2$, since
$1-s\le1-s^2$ on $[0,1]$. Thus
$\fn{Z_*-OY_*}^2=O(E_0^2/l)=O(\varepsilon)$.
Restoring both signs and the initial movement proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:gap}]
For fixed $d$ let $\delta=(\max_{\off} t_{ij}-a)_+$. We may
assume $\delta\le a/10$. For $p\ge10/a$,
\begin{equation}\label{eq:highdiv}
               \divi_p\gtrsim (1+a)^p p a^{-3}.
\end{equation}
Indeed in $A_{p-5-j}$ take $0\le j\le 1/a$ and allocate
$0\le r\le1/a$ exponents in total to the two smaller nodes.
There are $(r+1)(p-4-j-r)$ monomials for each choice of $j,r$,
each of size at least a fixed multiple of $(1+a)^p$. Sum over
$j,r$ in \eqref{eq:law}. Taking $p=\lceil1/\delta\rceil$ for
$\delta>0$, we have $(1+a+\delta)^p\lesssim(1+a)^p$.
Equations \eqref{eq:geometry} and \eqref{eq:highdiv}, using
$\omega_{f_p}=1$ and $\cE^*_{f_p}\ge0$, give
\[
           \min\Big\{d,M+\sum_{\off}\Psi(t)\Big\}
                         \lesssim n^2 a^3\delta .
\]
For $\delta=0$ take $p\to\infty$ at fixed sufficiently large $d$.
Since $n^2a^3\asymp d^{5/2}$, if $\delta\le c d^{-9/2}$
with $c$ sufficiently small, the matching is perfect and
Theorem~\ref{th:round} gives a complete system. For odd $d$
every matching leaves at least one label uncovered, which gives
the stronger claim directly.
\end{proof}

\section{Why ordinary two-point bounds fall short}\label{sec:lp}

The following calculation specializes the quadrature and
higher-degree test of \cite{BDHSS}. It concerns the energy problem
at the same cardinality $n$ as our theorem. Let $P_j$ be the
spherical zonal polynomials normalized by $P_j(1)=1$. The
two-point linear programming lower bound uses polynomial minorants
$h=\sum h_jP_j\le f$ on $[-1,1)$ with $h_j\ge0$ for $j\ge1$.
The bound per point is $nh_0-h(1)$.

\begin{proposition}\label{prop:lp}
For every sufficiently large $d$ the optimal two-point polynomial
bound is attained in degree at most five for all absolutely monotone
$f$. Whenever $f^{(6)}>0$ on $(-1,1)$, this bound is strictly
less than $\cE_f^*/n$. The same obstruction applies to minorants
with absolutely convergent zonal expansions.
\end{proposition}
\begin{proof}
Write $\mathbb E_d$ for integration with respect to the first
coordinate on $\Sphere^{d-1}$. Let $q(t)=t^3+At^2+Bt+C$ be the
monic polynomial proportional to
\[
 (1+a^2)(1+2a^2)t^3+(1-a^2)(1+2a^2)t^2
                -a^2(1+5a^2)t-a^2(1-a^2).
\]
Using the second and fourth moments gives
\[
 \mathbb E_d[(1-t)q(t)]=\mathbb E_d[t(1-t)q(t)]=0,\qquad
                       n\mathbb E_d q(t)=q(1).
\]
For $a$ small the three roots $v<u<s$ are in $(-1,1)$ and
\begin{align*}
 v&=-1+2a^2-6a^4+2a^6+O(a^8),\\
 u&=-a+a^3+O(a^4),\qquad s=a-a^3+O(a^4).
\end{align*}
Substitute in $q$ at the simple root near $-1$, and in
$q(ax)/a^2$ at the two simple limiting roots $\pm1$.
The coefficients and vanishing orders here and below are also
checked in \ttt{quadrature.py}.

Interpolate $n\mathbb E_d$ on $1,v,u,s$, obtaining a measure
$\mu$ with these nodes. Division by $(1-t)q$ shows exactness
through degree five. Its mass at 1 is one by the equation for
$\mathbb E_d q$. The other masses are positive by integrating
$1-t$ times the square of each of the three quadratic Lagrange
polynomials at $v,u,s$. The mass at $v$ is
\[
 r_v=\frac{n[(1-A-v)a^2+B+v(A+v)]}{(1-v)q'(v)}
           =1+10a^2+O(a^4),
\]
since the numerator of the Lagrange polynomial before normalization
is $(1-t)(t^2+(A+v)t+B+v(A+v))$.

We have $\int P_j\dd\mu=0$ for $1\le j\le5$. For the monic
degree-six zonal polynomial the integral is at least
$1-n\mathbb E_d t^6=1-15/(d+4)>0$ by exactness on lower terms.
For every $j\ge7$ one has
\[
 |P_j(t)|\le
        \E\big(t^2+(1-t^2)Y^2\big)^{7/2},
\]
where $Y$ is the first coordinate on the unit sphere in $\R^{d-1}$.
Indeed average $(x\cdot(e+\mathrm i w))^j$ over uniform unit $w$
perpendicular to a fixed unit $e$. The result is a zonal harmonic
equal to 1 at $e$, because the complex vector has square zero.
Take absolute values at $e\cdot x=t$ and use that the modulus of
the base is at most one. At $u,s$ the bound is $O(a^7)$ by the
eighth moment of $Y$. At $v$ it is $1-14a^2+O(a^4)$ by Taylor
expansion and $\E Y^2=1/(d-1)$. Consequently
\[
       \int P_j\dd\mu\ge1-r_v(1-14a^2+O(a^4))-O(na^7)
                       =4a^2+O(a^3)>0
\]
uniformly in $j\ge7$.

Every feasible lower bound per point is thus at most
$\int f\dd(\mu-\delta_1)$. This value is attained by the Hermite
interpolant at $v,u,s$ with each node doubled. Indeed the remainder
is nonnegative by the sixth divided difference, and the Newton
coefficients in the node order $v,v,u,u,s,s$ are nonnegative.
The products through degree four have nonnegative monomial
coefficients, hence nonnegative zonal coefficients by positivity
of tensor powers. For the fifth product
$(t-v)^2(t-u)^2(t-s)$ the coefficients in descending positive
degrees are
\[
              1,\quad 2+O(a),\quad 1+O(a),\quad
                       a+O(a^2),\quad -a^2+O(a^3).
\]
Passing to monic zonals changes the last one to $2a^2+O(a^3)$
by the cubic term, with a further $O(a^4)$ contribution from degree
five. The latter follows by removing two traces in degree five,
or from $\mathbb E_d t^6/\mathbb E_d t^2=O(a^4)$.
All coefficients of positive degree are therefore nonnegative.

The interpolant has the same off-diagonal sum in the benchmark and
in the quadrature by exactness. It lies strictly below $f$ at
the benchmark node zero whenever $f^{(6)}>0$ in the interior,
since zero is distinct from the three roots. This proves the
strict inequality. The quadrature argument for upper-bounding the
value of any feasible minorant passes to absolutely convergent
expansions by termwise summation.
\end{proof}

In particular the distinction between a projective code and its
signed spherical lift persists at arbitrarily large powers. The
proof of Theorem~\ref{th:single} uses correlations between several
contacts as well as the integrality of the labels. It leaves open
whether the entire positive cone can be covered in each sufficiently
large admissible dimension. Even a uniform conclusion for all
integer $p\to\infty$ would require control below the threshold
proved here.

\appendix
\section{A supporting inequality for the exponential}
\label{app:tangent}

\begin{proof}[Proof of Lemma~\ref{lem:leg}]
We first verify
\begin{equation}\label{eq:fdiff}
                     (F+3F')F''\ge(F')^2
\end{equation}
on the nonnegative half-line. Put $t=\sqrt x$. Multiplying the
difference by $8t^{10}$ and differentiating by
$(2t)^{-1}\mathrm d/\mathrm dt$ in the formula for $F$ gives
\[
 2t^4+\tfrac{33}2t^2-72+P(t)+P(-t),
 \qquad
 \begin{aligned}
 P(t)={}&e^t(-t^4+t^3-5t^2-27t+48)\\
       &+e^{2t}(t^3/4-13t^2/4+27t/2-12).
 \end{aligned}
\]
Terms below degree ten vanish by analyticity, and degree ten
vanishes since $F(0)=1/2$, $F'(0)=1/24$, $F''(0)=1/360$.
For even degree $l\ge12$, writing $v=l-12$, the coefficient times
$l!$ is
\begin{align*}
 2^{v+8}(v^3+7v^2-20v+96)
              -(2v^4+82v^3+1262v^2+8716v+22992).
\end{align*}
The cubic is positive for $v\ge0$. Replacing $2^v$ by $1+v$
bounds this below by
\[
           254v^4+1966v^3-4590v^2+10740v+1584>0
\]
since $1966v^2-4590v+10740$ has negative discriminant.
This proves \eqref{eq:fdiff}, strictly for $x>0$.

Subtract the right side of \eqref{eq:leg} from the left. For
fixed $x$ the difference is strictly convex in $y$, minimized at
the unique solution of
\[
            e^y F(x)-F(x_0)+3 F'(x_0)y=0 .
\]
The derivative of the minimum with respect to $x$ is
$e^y F'(x)-F'(x_0)$. To determine its sign, evaluate the left
side of the preceding equation at
$y_*=\log(F'(x_0)/F'(x))$. Division by $F'(x_0)$ gives
$K(x)-K(x_0)$ where
\[
 K=F/F'-3\log F',\qquad K'=1-(F+3F')F''/(F')^2 .
\]
All derivatives of $F$ are positive by its series. Hence $K$
is strictly decreasing. For $x>x_0$ the minimizing root lies above
$y_*$ and the derivative of the minimum is positive. For $x<x_0$
both inequalities reverse. At $x=x_0$ the minimum is zero at $y=0$.
This proves \eqref{eq:leg}. The coefficient $3/2$ cannot be
reduced uniformly. At $x_0=0$ the Hessian of the difference at
$(0,0)$ has determinant zero by equality in \eqref{eq:fdiff}.
Reducing the coefficient gives a negative quadratic direction with
$x>0$.

Finally set $x=z^2r^2$, $x_0=z^2$ and $y=zb$. Since
$z^2F(z^2)=D(z)(Q(z)-1)$ and $z^4F'(z^2)=D(z)$ we obtain
\[
 \frac{e^{zb}(\cosh(zr)-1)}{D(z)}
 \ge r^4+\big[Q(z)-2+z(Q(z)-1)b-\tfrac32 b^2\big]r^2 .
\]
By \eqref{eq:rz} the difference between the left side of
\eqref{eq:leg2} and $\mathcal R_z(b)$ is
\[
 r^4+\big[6b^2+Q(z)-2+3J(z)b\big]r^2-
                \frac{e^{zb}(\cosh(zr)-1)}{D(z)} .
\]
Use $3J(z)=z(Q(z)-1)$ to finish.
\end{proof}

\section{The lower half interval, including the zero limit}
\label{app:small}

This appendix and the next prove Proposition~\ref{prop:zero} and
the part of Proposition~\ref{prop:scalar} with $0<z\le1/2$.
All finite decimals used in a proof or as certificate data denote
exact rationals.

\subsection{A common normalization}
We use $q=z^2$, $D=D(z)$ and $\gamma_0=z^4/(24D)$.
Rescale by $(B,C,E,R)=z(b,c,e,r)$. In these two appendices $E,R$ denote
coordinates. Reverse one sign to take $R\ge0$. Put
\begin{align*}
 X&=B+\sigma C+\tau E+\sigma\tau R,\qquad
 \Delta=(\kappa-K_0)B^2+(A-\nu)(C^2+E^2),\\
 d_2&=2+q/(2D)-Q(z),\qquad
 d_3=(J(z)-z^3/(6D))/z,\\
 H_q(x)&=x^4-24\gamma_0 g(x)+q(d_3x^3-d_2x^2).
\end{align*}
Use the continuous extensions at $q=0$, in particular
$\gamma_0=1$ and $H_0(x)=x^4-24g(x)$.
For $q>0$ we have $H_q(x)=z^4\mathcal R_z(x/z)$.
By homogeneity, with the constants in \eqref{eq:smallparams}
the desired assertion is
\begin{equation}\label{eq:smalltarget}
             \av{H_q(X)}+\gamma_0 P_5(B,C,E,R)
                     \le \mathcal J(B,C,E,R)+q\Delta .
\end{equation}
For $q=0$ we require strictness away from the zero tuple. The
coefficient $\gamma_0$ multiplies the entire quintic.
For later reference, writing $w=w_0$, $u=\theta-w^2$ and
$L_0=2/5$ locally, we have
\begin{align}
 P_4={}&R^4+u^2 B^4+(6-K_0)B^2R^2+24w^2BCER\notag\\
       &+w^2(C^4+E^4+6C^2E^2)
        +[6wR^2-2w(\theta-3w^2)B^2](C^2+E^2).
 \label{eq:p4}
\end{align}

Let $h=1-q/15$. For $0\le q\le1/4$,
\begin{equation}\label{eq:qbounds}
  1\ge\gamma_0\ge h\ge59/60,\qquad
                 d_2\ge .033q,\qquad 0\le d_3\le1/3 .
\end{equation}
In fact the series for $D$ has terms $(j-1)q^j/(2j)!$ for
$j\ge2$, with successive ratios at most $q/15$. For $Dd_2$
replace $j-1$ by $j-2$, and for $3Dd_3$ replace it by 1,
using $3J(z)=z(Q(z)-1)$. Thus
$d_2\ge(q/30)(1+q/28)(1-q/15)\ge.033q$.
Also $Q(z)\ge(12/q)(1+q/6)(1-q/15)>48$ for $q>0$.
This proves \eqref{eq:allowed} for \eqref{eq:smallparams}.

\subsection{Longitudinal surplus}
Set $C=E=0$ for the moment, and subtract the left side of
\eqref{eq:smalltarget} from the right. The surplus is at least
\begin{equation}\label{eq:nearbase}
    (h-u^2)B^4+\frac h{30} B_+^6+
              qB^2(.173-B_+/3)+c_0 B^2 R^2 ,
\end{equation}
where $x_+=\max(0,x)$, and
\[
 c_0=\begin{cases}
 .01665+.393|B|,&B\le0,\\
 1,&B>0,\ q\le6.2 B,\\
 0,&B>0,\ q>6.2 B .
 \end{cases}
\]
At $R=0$ use $24g(B)\ge B^4+B^5/5+B_+^6/30$ by Taylor's theorem.
For the change with $R$ use \eqref{eq:leg2} in the scaled variables.
The available coefficient of $B^2R^2$ is at least
$K_0-7.5-L_0\gamma_0 B$, sufficient in the first and third cases
since in the third $B<.25/6.2$.

In the second case a stronger support follows from $B>0$.
Use the first four terms of $e^B$ and the convexity of $F$
from Lemma~\ref{lem:leg} to obtain
\[
 e^B F(R^2)\ge (1+B)F(q)+(R^2-q)F'(q)
                      -Bq F'(q)+B^2/4+B^3/12.
\]
Here for the linear term in $B$ we discarded $BR^2F'(q)$, and
for the higher terms used $F(R^2)\ge1/2$.
Since $F'(q)=1/(24\gamma_0)$, the coefficient available is now
\[
       K_0-6+6\gamma_0-q/B+(2-L_0)\gamma_0 B\ge1.
\]
All these estimates pass continuously to $q=0$ with the indicated
case distinction.

The first three terms of \eqref{eq:nearbase} always dominate
$.001B^4$. Only $.173-B_+/3<0$ needs checking. Set $q=1/4$ and
$h=59/60$ for a lower bound, divide by $B^2$ and subtract
$.001B^2$. The resulting polynomial
\[
      \frac{59}{1800}B^4+(59/60-u^2-.001)B^2-B/12+.173/4
\]
is positive, since replacing the quartic term by its tangent at
$.76$ gives a quadratic with positive leading coefficient and
negative discriminant.

\subsection{The two transverse variables}
Write $m=|B|+R$. In this appendix take $0\le m\le2$, with no
restriction on $C,E$. For $v=\pm R$ put $x=B+v$ and
$Y_\pm=(C\pm E)^2$, keeping both choices at $R=0$. The change in
the left side minus the right side of \eqref{eq:smalltarget} upon
restoring $C,E$ is at most the sum over the two signs of
$K Y_\pm-HY_\pm^2$, where for each sign
\begin{align}
 K={}&3wR^2-w(\theta-3w^2)B^2+6w^2 Bv+
                  \tfrac32 L_0\gamma_0 B^2 v\notag\\
     &-6h(e^x-1-x)+q(x_+/2-.0045-.0165q),\notag\\
 H={}&h e^x/2-w^2/2-.075 B_+ .\label{eq:khnear}
\end{align}
Indeed the change from $-24\gamma_0 g$ for each sign is
\[
 -12\gamma_0\left[e^x\big(\cosh\sqrt{Y_\pm}-1\big)
                              -(1+x)Y_\pm/2\right].
\]
Keep the linear and quadratic terms of the cosh series in $Y_\pm$.
Use $4CE=Y_+-Y_-$ and
$C^4+E^4+6C^2E^2=(Y_+^2+Y_-^2)/2$ in \eqref{eq:p4}.
The term $3L_0\gamma_0 B C^2 E^2$ is at most
$.075 B_+(Y_+^2+Y_-^2)$. The remaining cubic and quadratic
contributions per sign are $3qd_3 x Y_\pm/2$ and
$-q(d_2+A-\nu)Y_\pm/2$. Apply \eqref{eq:qbounds}.

At $m=0$ we have $H>0$ and $K\le0$, so the assertion follows
immediately. For $0<m\le2$ we verify $H>0$ and that
\eqref{eq:nearbase} is at least the sum of the two costs
$K_+^2/(4H)$. This proves the comparison for all nonnegative
$Y_\pm$.

\subsection{Interval verification}
Here are the details of \ttt{NearTest.py}. Use the variables
$m\in[0,2]$, $b=|B|/m\in[0,1]$ and $q\in[0,1/4]$ and a fixed
sign $s$ of $B$. Set $r=1-b$ and $y=x/m=sb\pm r$, using the
exact constant $s$ for equal signs. Divide \eqref{eq:nearbase}
by $m^4$ and $K$ by $m^2$.
Bound $6(e^x-1-x)/x^2$ from below on the input interval by its
degree-nine Taylor polynomial at the left endpoint. This is valid
by the increasing integral $6\int_0^1(1-t)e^{tx}\dd t$ and the
odd Taylor lower bound for the exponential. Use
$.59\le1.5L_0\gamma_0\le.60$ according to the sign of $v$.

For the last term of $K/m^2$ write
$\alpha=y_+/2$, $d'=.0045+.0165q$. The positive part of
$q(\alpha m-d')/m^2$ is at most $q\alpha^2/(4d')$, increasing in
both $q$ and $\alpha$. This permits boxes touching $m=0$.
The routine \ttt{upq} also uses direct interval bounds for $m>0$
and monotonicity in $m$ on either side of $\alpha m=2d'$ when the
whole box lies on one side.

If both upper bounds for $K$ are nonpositive, the longitudinal
surplus suffices. Otherwise compare the sum of the two upper costs
with the normalized lower bound in \eqref{eq:nearbase}. For
positive $B$ test $c_0=1$ first. Unless $5\sup q\le31\inf B$,
also test $c_0=0$ on the possible branch $q>6.2 B$. There
$B<.041$, so $.173-B/3\ge.159$, and
\[
        \frac q{m^2}\ge
        \max\left\{\frac{\inf q}{(\sup m)^2},
                         \frac{6\inf b}{\sup m}\right\}.
\]
Where $.173-B/3$ may be negative in the original box, the verifier
combines the first three terms of \eqref{eq:nearbase} into a
coefficient on $B^4$ with lower bound $.001$. It caps this lower
bound by the lower endpoint of $h-u^2+hB^2/30$ before using any
additional $.159q B^2$ in the branch $q>6.2B$. This avoids counting
the same positive contribution twice.

All elementary operations round outwards on the lattice $2^{-120}
\mathbb Z$. To enclose an exponential at a nonnegative argument
divide by a power of two down to $[0,2^{-28}]$, add the interval
$[0,x^4]$ to the cubic Taylor polynomial, and square back. Use
reciprocals on the negative half. A failed test bisects one variable
at a dyadic midpoint, keeping both boundaries. The nonpositive and
nonnegative signs of $B$ used respectively 3,603 and 191 visited
nodes, of maximum depths 21 and 8.

\subsection{Strictness at zero}
At $q=0$ and $B\ne0$ the bound on $24g(B)$ in the proof of
\eqref{eq:nearbase} has strictly positive surplus, which was
never spent in the transverse test. If $B=0$ and $R>0$ the
longitudinal surplus at $q=0$ equals
$24(\cosh R-1-R^2/2)-R^4>0$, while the lower bound
\eqref{eq:nearbase} is zero. If $m=0$, one nonzero transverse
variable gives a strictly negative change in the adverse direction
since both quadratic coefficients $-H$ in $Y_\pm$ are negative.
This proves the required strictness for all nonzero tuples with
$m\le2$.

\section{The complementary region by angular subdivision}
\label{app:far}

Continue with \eqref{eq:smalltarget}, now for $m=|B|+R\ge2$,
still with $0\le q\le1/4$. We verify strict inequality on this
whole region. The agreement at $m=2$ uses identical parameters.

\subsection{Two endpoints for the scaled degree}
Divide the right side minus the left side of \eqref{eq:smalltarget}
by $\gamma_0$. A lower bound is
\begin{equation}\label{eq:farstart}
        24\av{g(X)}-P_4-P_5-
                 q\{\xi P_4+\zeta\av{X^3}-\Delta\},
\end{equation}
where
\[
    \xi=\frac{\gamma_0^{-1}-1}{q}\in[1/15,.0672],\qquad
    \zeta=\frac{d_3}{\gamma_0}\in[1/3,.337].
\]
Indeed the omitted terms are
$q d_2\av{X^2}/\gamma_0+q(\gamma_0^{-1}-1)\Delta\ge0$.
The coefficients of $q^j$ in the expansions of $\xi,\zeta$ are
$24(j+2)/(2j+6)!$ and $8/(2j+4)!$ respectively, for $j\ge0$.
Bound the tails from $j=2$ by twice the first omitted terms at
$q=1/4$. The lower bound \eqref{eq:farstart} is affine in $q$
for fixed $\xi,\zeta$, so it suffices to take $q=0,1/4$ with
the two coefficient intervals used independently.

\subsection{The inverse radius}
Let $\rho=|B|+R+|C+E|+|C-E|$ and take the simplex coordinates
\[
 (a_0,r,u,v)=(|B|,R,|C+E|,|C-E|)/\rho,\quad
 D_0=a_0+r,\qquad t=1/(|B|+R)\in(0,1/2].
\]
Thus $1/\rho=D_0 t$. Put $b=\pm a_0$,
$c=(u+v)/2$, $e=(u-v)/2$ and $Z_*=(b,c,e,r)$. The linear
forms $f$ for the four normalized contacts are
$b+r\pm u,b-r\pm v$. The average over contacts and the three
polynomials $P_4,P_5,\Delta$ are unchanged by reversing either
sign of $C+E,C-E$ independently. In particular $ce=(u^2-v^2)/4$.

The function $F_0(x)=24g(x)/x^4$ with $F_0(0)=1$ is convex on
the real line by its integral representation in
Section~\ref{sec:scales}. For each contact separately let
$A_f+B_f x$ be a tangent lower bound at any real argument.
Divide \eqref{eq:farstart} by $\rho^5$ and use the tangents.
The result is bounded below by
\begin{equation}\label{eq:farcubic}
 \begin{split}
    &\av{B_f f^5}-P_5(Z_*)+
     t D_0\{\av{A_f f^4}-(1+q\xi)P_4(Z_*)\}\\
    &\qquad -t^2 q\zeta D_0^2\av{f^3}
                +t^3 q D_0^3\Delta(Z_*).
 \end{split}
\end{equation}
Each coefficient is homogeneous of degree five on the angular
simplex, while the dependence on $t$ has degree at most three.
The tangent choices may vary on each closed cell. There is no
upper cutoff on $\rho$.

\subsection{A finite certificate}
The file \ttt{far.tree} contains two rooted binary trees in preorder
for $b=-a_0,+a_0$. An internal node gives two vertex indices.
The edge is bisected, replacing one of its endpoints in each of
the two children. The file \ttt{verify\_far.py} constructs the
homogeneous polynomials by multiplication in four variables. At
a split it substitutes the new barycentric coordinates. For a
replacement of vertex $i$ by its midpoint with vertex $j$, this
takes $x_i$ to $x_i/2$ and $x_j$ to $x_j+x_i/2$ in the old
coordinate functions. Multiplication by $2^5$ clears the denominators.
Each leaf marked \ttt{T} lists groups of five integers. The first
integer $l$ gives the next interval length $2^{-1-l}$, with
$0\le l\le10$. The four remaining integers divided by $2^{15}$
are the tangent arguments for the four forms, in the order above
with plus first. The interval lengths must sum to $1/2$.

For completeness the tangent routine in \ttt{exact.py} uses the
following arithmetic. The input $|x|\le64$ is divided by 128.
At scale $N=2^{256}$, degree 60 Horner evaluation of the exponential
rounds each step down. In units of $1/N$ the absolute error of
the roundings is below two by the geometric sum, and the tail
is below one since $2N<61!\,2^{61}$. Enlarge by four units
in each direction and square outwards seven times. The formulas
\[
        F_0'(x)=\frac{24(e^x-1-x-x^2/2)/x^3-4F_0(x)}{x},
               \qquad A_f=F_0(x)-xF_0'(x),\quad B_f=F_0'(x)
\]
are affine in $e^x$ for fixed nonzero $x$. Evaluate at both
endpoints. At zero use $(1,1/5)$ exactly.
At scale $S=10^{30}$ the routine verifies absolute error at most
$2/S$ for each returned coefficient. Accordingly subtract
$2(a_0+r+u+v)^5/S$ in both the constant and the linear coefficient
of \eqref{eq:farcubic}. This bounds the errors even coefficientwise
since the absolute coefficients of each $f$ and of $D_0$ are at
most those of the coordinate sum.

For every angular monomial use the worse endpoint of the interval
for each uncertain coefficient, rounding down. At $q=0$ it suffices
to test the two endpoints in $t$. At $q=1/4$ the Bernstein
coefficients of $B+A t+C t^2+D t^3$ on $[p_0,p_1]$ are
\[
       B+\frac{A(x+y+z)}3+\frac{C(xy+yz+zx)}3+Dxyz
\]
for triples of endpoints with zero through three copies of $p_1$.
The program checks strict positivity after clearing denominators.
This gives strict positivity on the whole simplex, including its
faces, since at least one degree-five monomial is positive.

The certificate has 286 angular leaves, maximum depth 16 and
889 radial intervals with 1,923 distinct tangent arguments.
A second verifier, \ttt{FarReplay.py}, computes polarized values
by fifth mixed differences at sums of vertices. For a homogeneous
quintic the fifth mixed difference is $5!$ times its associated
symmetric multilinear form, by expanding and cancelling all terms
missing a direction. The 56 multisets of five out of four vertices
thus test the angular coefficients without substitution matrices.
It encloses the tangents by direct series for $F_0-xF_0'$ and
$F_0'$, using coefficients $24(1-j)/(j+4)!$ and
$24(j+1)/(j+5)!$ through degree 340. Each tail has absolute value
below $10^{-90}$ for $|x|\le64$ by the ratio test with the explicit
factorial bound in the verifier. All $889\cdot56\cdot2\cdot4=
398{,}272$ checks passed. Together with Appendix~\ref{app:small}
this proves Proposition~\ref{prop:zero} and the required part of
Proposition~\ref{prop:scalar}.

\section{From one half to infinity}\label{app:bridge}

Here we prove the remaining part of Proposition~\ref{prop:scalar}.
The input \ttt{price.tbl} consists of 61 rows of exact decimal
rationals. The columns, in order, are
\[
       s,h,w,\lambda,\gamma,A,\kappa,T,
                L_1,L_2,m_3,l_3,m_5,x_5,l_5,m_7 .
\]
In this appendix $s=s_*$ is the finite anchor, and $h=0$ in the
last row represents $\infty$. The rows cover $[1/2,\infty]$ by
consecutive intervals $[s,h]$. Write $\mu=\min(s,1)$, and set
\[
  \nu=6(1-w),\qquad k_0=6(1-w^2),\qquad
       D=D(s),\quad Q=Q(s),\quad J=J(s).
\]
We use $\Pi_1$ without the second completion. Before forming
$P_{\rm odd}$ multiply $m_3,l_3,m_5,x_5$ by $\mu$, and
$l_5,m_7$ by $\mu^3$. With the resulting coefficients set
\begin{align}
 P_{\rm odd}={}&L_1 b(r^2-1)+L_2[b(r^2-1)+2cer]
          +m_3 b^3+l_3 b^3(r^2-1)\notag\\
     &+m_5 b^5+x_5(b^3r^2+3b^2cer)+l_5 b^5(r^2-1)+m_7 b^7 .
 \label{eq:pricepoly}
\end{align}
The initial tests are $\gamma\ell_s>\ell_h$, $A>0$, $T\ge0$,
$A+T<4$ and $0<\kappa<2A-A^2/(4+Q(h))$. By the monotonicity
in Section~\ref{sec:scales} these suffice for the parameter
conditions on the whole interval. Thus only \eqref{eq:target}
at the single anchor remains. We may take $r\ge0$ by reversing
one sign together with the corresponding transverse coordinate.

\subsection{Bounds at infinity}
Set $y_\pm=c\pm e$, $Y_\pm=y_\pm^2$ and
\[
       M_0=\max(|b|,r,|y_+|,|y_-|),\qquad
       W=\max(b+r+|y_+|,b-r+|y_-|).
\]
We can restrict to $M_0\le2^{28}$ and $sW\le224$.
For this reduction each row is checked to satisfy
\begin{gather*}
 1/4\le s\le40,\quad D>10^{-4},\quad 0<Q<300,\quad
 0<J<30,\quad 1\le\gamma<1.5,\\
 0<A<4,\quad 0\le T<4,\quad 0<\kappa<8,\quad 1<\lambda<2,\quad
                         0<\nu,k_0<6 .
\end{gather*}
The last eight coefficients in the table are in $[0,20)$, with
$m_7>.00099$ before rescaling. Each contact has magnitude at most
$3M_0$. Move the right side of \eqref{eq:target} to the left and
discard the nonpositive radical term. Upon deleting the four
negative exponentials the resulting polynomial has magnitude
at most $10^7\max(1,M_0)^7$. The same bound with exponent five
applies upon removing
$l_5 b^5 r^2+m_7 b^7$. For example, the constant and linear parts
from the exponentials cost at most $1.5\cdot10^4(1+120M_0)$,
and the other terms through degree five cost less than
$10^5\max(1,M_0)^5$ by the triangle inequality.

For $M_0\ge2^{28}$ and $b<-M_0/4$ the omitted seventh-degree
terms are nonpositive, with
\[
    -m_7 b^7>(.00099/64)(M_0/4)^7>10^7 M_0^5 .
\]
If $b\ge-M_0/4$, then $W\ge M_0/4$ since $W\ge b+r$ and
$W\ge b+\max(|y_+|,|y_-|)/2$. As $D<e^{44}$, one negative
exponential has magnitude at least $e^{M_0/16-44}/4$, which
dominates $10^7 M_0^7$ already at $2^{28}$ and hence beyond.
For $M_0\le2^{28}$ with $sW>224$ use
$e^{180}/4>10^7(2^{28})^7$ instead.

\subsection{Lower estimates for the radical}
Set $B=b^2+r^2$ and $S_2=B+c^2+e^2$ as in Section~\ref{sec:targets}.
For any of the following choices of $\alpha$ we have
\begin{equation}\label{eq:radical}
      \mathcal B(b,c,e,r)\ge
                    \alpha(1-B)-\alpha_+(c^2+e^2).
\end{equation}
One may take $0$ or $1$ everywhere, $11/10$ if $b\ge-1/4$, or
$-\beta$ with $\beta\ge0$ satisfying
\[
                \beta^2(2+\sqrt B+(-b)_+)\le4.
\]
Indeed for $S_2\le1$ use
$\mathcal B\ge2(1-S_2)/\sqrt{3-b}$ and $b\ge-1$.
For $S_2\ge B\ge1$ replace $-b$ by $(-b)_+$ in the denominator.
The resulting function of $S_2$ is increasing, as follows from
$4\sqrt{S_2}(2+\sqrt{S_2}+(-b)_+)>S_2-1$.
The primary check uses the larger denominator obtained by
$\sqrt B\le |b|+r$, and the second uses $\sqrt B$ directly.
In all remaining cases the proposed lower bound is nonpositive. It suffices for one of the choices
to succeed on each box.

\subsection{Eliminating the transverse displacements}
Let $\sigma_b$ be the sign of $b$, with either convention at
zero. For a permitted $\alpha$ in \eqref{eq:radical} put
\begin{align*}
 L={}&L_1+L_2+\alpha T\sigma_b,\\
 F={}&k_0(1-r^2)-\kappa+
 b[\alpha T\sigma_b+m_3+l_3(r^2-1)+x_5r^2]\\
 &-b^2\lambda(2-\lambda)+b^3[m_5+l_5(r^2-1)+m_7 b^2],\\
 \tau={}&\gamma/(2D),\qquad \chi=(8\gamma-2\lambda-k_0)/16.
\end{align*}
For $v=\pm r$ write $x=b+v$, and define
\begin{align*}
 K_0(v)={}&\gamma(Q-2)+\nu-A+3\gamma J x+
       (6\gamma-\nu)v^2+(12\gamma-2k_0)bv\\
 &+(6\gamma-6\lambda-\nu+\lambda\nu)b^2+
       (L_2+\tfrac32 x_5 b^2)v +\alpha_+ T|b|-\tau s^2 e^{sx},\\
 \Phi_v(Y)={}&\tfrac12 K_0(v)Y+\chi Y^2-
               \tau e^{sx}\left(\cosh(s\sqrt Y)-1-s^2Y/2\right).
\end{align*}
In this appendix $K_0(v)$ is a function, distinct from the
constant in \eqref{eq:smallparams}. Each row is checked to have
$\chi<0$, $k_0-6\lambda<0$. Expanding \eqref{eq:rz},
\eqref{eq:pi} and \eqref{eq:pricepoly} with \eqref{eq:radical}
bounds the left side minus the right side of \eqref{eq:target} by
\begin{equation}\label{eq:envelope}
    \tfrac\gamma2[\mathcal R_s(b+r)+\mathcal R_s(b-r)]
        + L b(r^2-1)+F b^2+\Phi_r(Y_+)+\Phi_{-r}(Y_-).
\end{equation}
Indeed $4ce=Y_+-Y_-$, $2(c^2+e^2)=Y_++Y_-$, and the only
discarded product is $(k_0-6\lambda)Y_+Y_-/8$.

On a box in $(b,r)$ use an upper bound $K$ for $K_0(v)$.
The concave part $3\gamma J x-\tau s^2e^{sx}$ is bounded by its
tangent at the midpoint of the $x$ interval, or by dropping the
negative exponential. When $sx>200$ throughout the interval one may
use $K=-1$, since the other terms have magnitude below $10^{32}$
and $\tau s^2e^{200}>10^{60}$. Put $x_0=\inf(b+v)$ on the box.
In $\Phi_v$ replace $K_0(v),x$ by $K,x_0$, which increases the
function for $Y\ge0$ by the nonnegative even series in the last
parentheses. The resulting upper function is concave. If $K\le0$
it is nonpositive. For $K>0$ two upper bounds are
\begin{equation}\label{eq:easy}
                     -K^2/(16\chi),\qquad
                     K(224/s-x_0)_+^2/2 .
\end{equation}
The second uses $s(x+\sqrt Y)\le224$ on the region left to test.

For a sharper bound propose $q>0$ and set
$y=sq$, $e_\pm=e^{s(x_0\pm q)}$, $e_0=e^{s x_0}$.
If
\[
       K+4\chi q^2-\tau s^2\left(\frac{e_+-e_-}{2y}-e_0\right)\le0,
\]
the tangent to the upper function at $Y=q^2$ has nonpositive
slope. Its intercept is therefore an upper bound on the half-line,
equal to
\[
          -\chi q^4+\tau\left[\tfrac14 y(e_+-e_-)
                         -\tfrac12(e_++e_-)+e_0\right].
\]
A floating-point bisection proposes $q$ only. The slope test and
intercept are computed by outward intervals. The verifier may
always fall back on \eqref{eq:easy}, so convergence of the bisection
plays no role.

\subsection{The two zeros and the covering test}
The maximum of $\mathcal R_s$ on an interval occurs at an endpoint
or at one of $0,1$ if present. In fact $\mathcal R_s^{(5)}<0$,
so its derivative has at most four distinct zeros. The derivative
vanishes at $-1,0,1$ by the node identities, and the second
derivative signs there are checked to be $+,-,-$, respectively.
There is a fourth zero in $(0,1)$, a minimum. This proves the
maximum rule. On a box extending far into a large positive
exponential it is also valid to keep only the polynomial upper
bound obtained by dropping the exponential.

Near $b=0$, $r=r_*\in\{0,1\}$ use Taylor's theorem with exact
cancellation. Put $q=r-r_*$ here. Let $p_\pm$ be upper bounds
for $\gamma\mathcal R_s''/4$ on the paths from $\pm r_*$ to
$b\pm r$. The two initial values sum to zero and each initial
derivative vanishes. When both $K_0(v)$ are nonpositive,
\eqref{eq:envelope} is at most
\begin{equation}\label{eq:taylortest}
 \begin{split}
 &(p_++p_-+F)b^2+(p_++p_-)q^2+2(p_+-p_-)bq\\
 &\qquad+\begin{cases}
                L(1+r)bq,& r_*=1,\\
                Lb q^2-Lb,&r_*=0 .
           \end{cases}
 \end{split}
\end{equation}
For $r_*=0$ check $\sigma_b L\ge0$ and discard $-Lb$.
Enclose the two diagonal coefficients from above by negative
numbers. If the sign of $bq$ is fixed one needs only the positive
part of the cross coefficient after multiplying it by that sign.
Otherwise take its absolute value. Its square must be less than
four times the product of the two diagonal upper bounds, or the
adverse cross term must vanish. This certifies a nonpositive
quadratic form throughout the box, even if the zero itself lies
outside the box.

The verifier \ttt{BoxBridge.cpp} begins with the intervals
$[0,1/4]$ and $[2^j,2^{j+1}]$, $-2\le j\le27$, for each of
$|b|,r$, and both signs for $b$. A box wholly in $s(b+r)>224$
needs no further test. Otherwise the verifier tries the permitted
lower bounds on the radical. Each trial must verify either the
Taylor test or the direct upper bound \eqref{eq:envelope}, including
both transverse costs. A failed box is split on a longest side
at an interior dyadic point. Any unresolved box causes rejection.
The endpoint checks, subdivision and tail estimates prove the
remaining cases of Proposition~\ref{prop:scalar}.

\section{Independent replay}\label{app:replay}

All computations used for the scalar inequalities are in
\ttt{checks/}. From the source directory run
\[
                     \ttt{sh checks/replay.sh}
\]
with an unoptimized Python interpreter (version 3.9 or later),
a C++17 compiler and the GMP and MPFR development libraries.
The command above runs the arithmetic checks only. For the
full archive check via \ttt{check.py} use Python 3.10 or later.
The script uses \ttt{pkg-config} by default. The optional argument
\ttt{small} runs the Python checks alone, \ttt{quick} adds the first
C++ verifier, and \ttt{mpfr} adds the second one instead. The default
runs both. The numerical inputs are \ttt{far.tree} and
\ttt{price.tbl}. The script checks their digests, the rational
endpoints in $s$ and the identities in Section~\ref{sec:lp} before
the scalar tests. All modes also run \ttt{checks/lean\_rows.py}.
It reads the Lean sources supplied with the paper to compare all
61 rows with their scaled integers. This requires no Lean installation.
Appendices~\ref{app:small} and \ref{app:far} describe the integer
arithmetic in the Python tests.

\subsection{Arithmetic for the upper half}
The first C++ verifier uses IEEE 754 binary64 with gradual underflow,
rounding to nearest and no contraction. The next representable
number outwards encloses each endpoint after an elementary arithmetic
operation. An exact sign change or selection of an endpoint needs
no enlargement. The input decimals and an exponential table are
enclosed using MPFR at 120 bits with directed conversion. To compute
$e^x$ for $-700\le x<700$ write
\[
       x=k+j/4096+u,\qquad k=\lfloor x\rfloor,\quad
       j=\lfloor4096x\rfloor-4096k .
\]
Use the table for $e^k,e^{j/4096}$ and bound $e^u$ by
$1+u+u^2/2+u^3/6+[0,1]u^4$ for $|u|<.001$. Below $-700$,
$[0,2^{-996}]$ suffices, as does the implemented interval with
upper endpoint the binary64 conversion of $10^{-300}$.
For a wide box one may discard a negative exponential term in
$\mathcal R_s$ instead of evaluating the function at the endpoints.

The separate program \ttt{IndependentBridge.cpp} uses 96-bit MPFR
interval arithmetic with directed rounding, including division and
square roots. It evaluates exponentials directly, with the shortcut
$[0,2^{-560}]$ below $-400$. It starts each magnitude grid with
$[0,1/2]$ and then the intervals $[2^j,2^{j+1}]$ for $-1\le j\le27$,
and breaks subdivision ties in the other direction. Its choice of
$\beta$ uses $\sqrt B$ in Appendix~\ref{app:bridge}. In both programs
an ordinary floating-point suggestion is allowed for a test point
of a supporting line. Its validity is checked on the resulting
dyadic value. The subdivision stops with failure if an unresolved
box reaches a depth or work limit. The two programs need not visit
the same boxes. Each must verify all 61 parameter intervals.

These computations test scalar propositions. The passages from
asymptotic estimates to absolute constants in the main theorems
are analytic. The programs supply no numerical value of $d_0$.

The entry point of the Lean~4.36 proof is
\ttt{Kerdock.energy\_results} in \ttt{EnergyMain.lean}.
Its conclusion \ttt{FullEnergy} includes the comparison and
stability bounds for arbitrary lists, the positive mixture
criterion and a common two-point witness. It also proves
attainment in sufficiently large classical dimensions under the
slope hypothesis. The proof uses a separate derivation of the
scalar estimates. Neither interval program supplies a premise.
See \ttt{CLAIMS.md} for the correspondence of the normalizations
and \ttt{proof-index.json} for the kernel inspection records.

\section*{Research assistance}
OpenAI Codex assisted with proof development, Lean formalization,
certificate construction and verification, literature searches
and drafting. The supplementary material identifies the
scope of the computational checks. The author is responsible for the mathematical claims.

\end{document}